\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=30mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\ifdefined\XeTeXversion
  \DeclareMathAlphabet{\mathbf}{TU}{lmr}{b}{n}
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\allowdisplaybreaks
\title{Primitive zeros of quartic forms modulo the square of an odd prime}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove that every integral homogeneous quartic in at least
nine variables has a primitive zero modulo $p^2$ for every odd
prime $p$. Eight variables do not suffice, for any such $p$.
The proof studies reductions all of whose rational zeros are
singular. Over the field of three elements it uses rank bounds
at these zeros, affine slices taking only two values, and a
count in the variables absent from the reduction. Several
small finite classifications are checked by exact enumeration.
The result excludes a two-block construction and constrains
minimal integral models. It does not decide Heath-Brown's
question whether an anisotropic quartic in at least seventeen
variables exists over $\mathbb Q_p$ for some odd prime $p$.
\end{abstract}

\section{Introduction}

Throughout, $p$ is an odd prime and $k=\mathbb F_p$.
A vector over $\mathbb Z/p^a\mathbb Z$
or $\mathbb Z_p$ is \emph{primitive} if at least one coordinate
is a unit.

\begin{theorem}\label{main}
Let $p$ be an odd prime. Every homogeneous quartic
$F\in(\mathbb Z/p^2\mathbb Z)[X_1,\ldots,X_n]$ with $n\ge9$
has a primitive zero. For each $p$ there is an eight-variable
homogeneous quartic without such a zero.
\end{theorem}

To see sharpness choose any $k$-basis of $\mathbb F_{p^4}$.
The determinant of multiplication gives the norm, an
anisotropic quartic in four coordinates over $k$. Lift its
coefficients to integers to get $D$. For disjoint blocks
$y,z$, the congruence $D(y)+pD(z)\equiv0\pmod{p^2}$ first
forces $y\equiv0\pmod p$, then $z\equiv0\pmod p$.

Chakri and Hanine \cite[Theorem~3.1, p.~394]{CH01} proved
a result for $p>36$ which also treats polynomials without a
constant term that need not be homogeneous. Their correction,
in particular Remark~1 on p.~392, explains a problem with
an earlier argument. Theorem~\ref{main} concerns homogeneous
forms only. We give a proof for all odd primes without
using a large-field classification as a black box. Related
constructions appear in \cite[Section~3]{CH03}.

Heath-Brown \cite[Question~3, p.~5]{HB} asks about a quartic
counterexample to Artin's conjecture for $p\ne2$. If a
nine-variable quartic $G$ had no primitive zero modulo $p^2$,
then $G(x)+p^2(D(y)+pD(z))$ would give a seventeen-variable
$p$-adic obstruction. Indeed, after scaling each nonzero
block to be primitive, the two summands would have valuations
in disjoint sets of residue classes modulo four.
Theorem~\ref{main} excludes the required $G$. More general
obstructions can involve higher powers of $p$ and mixed terms.

A polynomial \emph{depends on at most $b$ linear forms} if it
is a polynomial in $b$ linear forms defined over $k$. An
identically vanishing restriction means a polynomial identity.

\begin{theorem}\label{classification}
Suppose every $k$-rational zero of a quartic form $f$ on
a finite-dimensional $k$-space $V$ is singular. At least one
of the following holds:
\begin{enumerate}
\item $f$ vanishes identically on a linear subspace of
codimension at most four.
\item $f=c(A^2+\alpha B^2)$ for quadratic forms $A,B$ over
$k$ and $c,\alpha\in k^\times$ with $-\alpha$ nonsquare.
\item $p=3$ and $f$ depends on at most six linear forms.
\end{enumerate}
\end{theorem}

The alternatives need not be disjoint. The third is a
dimension bound sufficient for the congruence problem.

\subsection*{Conventions and strategy}
For a nonzero rational zero $e$ put
\[
 q_e(v)=[s^2]f(se+v),\qquad R_e=\operatorname{rad}(q_e).
\]
The $s^4$ and $s^3$ coefficients vanish by singularity.
The polar bilinear form of $q_e$ is the Hessian at $e$.
In particular $e\in R_e$. For two rational zeros $e,h$,
\[
 f(se+th)=s^2t^2 q_e(h), \qquad q_e(h)=q_h(e).
\]
The two points therefore span a line of zeros if $q_e(h)=0$.
In that case $h\in R_e$. Indeed, the gradient on the line
is a homogeneous cubic vanishing at all its rational points,
hence is identically zero even for $p=3$, since there are at
least four projective points. Its coefficient at $s^2t$
gives the claim. Anisotropy for a degenerate tangent
form below refers to its nondegenerate quotient.

For $p\ge5$ the proof uses restrictions through pairs of
zeros. Over $\mathbb F_3$ we first deal with large ranks,
split tangent planes and rank-one points. We organize the
remaining rank-two anisotropic tangent forms by the
codimension of $R_e\cap R_h$ on a line of zeros. Coincident
radicals lead to the last two sections of the finite-field
analysis.

\section{From the classification to primitive congruences}
\label{passage}

We use the elementary Chevalley--Warning argument.
If polynomials $g_j$ over $k$ have sum of degrees less than
the number $n$ of variables, the number of common zeros is
divisible by $p$. Indeed sum the indicator
$\prod_j(1-g_j^{p-1})$ over $k^n$. Each monomial has an
exponent less than $p-1$ in at least one variable, and
summing in that variable gives zero in $k$. When the origin
is a common zero, a nonzero common zero follows.

\begin{proof}[Proof of Theorem~\ref{main} assuming Theorem~\ref{classification}]
Lift the coefficients to integers and put $f=F\bmod p$.
If $f$ has a nonsingular zero it is nonzero by homogeneity.
Lifting it to a vector $v$ and replacing $v$ by $v+pu$ changes
$F(v)/p$ modulo $p$ by $df(v)u$, giving the desired primitive
zero. Suppose all zeros are singular.

In the first alternative lift a basis of the given subspace
to an integral matrix $T$ with at least five independent
columns modulo $p$. The polynomial $F(Tx)/p$ is integral
and has degree at most four. It has a nontrivial zero modulo
$p$ by Chevalley--Warning. In the second alternative lift the
displayed expression for $f$ coefficient by coefficient, writing
\[
 F=\widetilde c(\widetilde A^2+
     \widetilde\alpha\widetilde B^2)+pG.
\]
Chevalley--Warning applied to $A,B,\bar G$ gives a nonzero
common zero over $k$, since $2+2+4<9$. Any lift works.

In the third alternative change coordinates over $k$ and
lift the change by a matrix invertible modulo $p^2$. Write
$F(u,v)=H(u)+3G(u,v)$ where $u$ has at most six coordinates
and $v$ has at least three. Put $h=H\bmod3$. For each zero
$u$ of $h$ choose representatives $\widetilde u$ and put
$c(u)=H(\widetilde u)/3\bmod3$. Set $c(u)=0$ elsewhere.
The number of residue vectors whose chosen representatives
give a zero modulo nine is congruent modulo three to
\[
 \sum_{u,v}(1-h(u)^2)
       \bigl(1-(c(u)+\bar G(u,v))^2\bigr).
\]
Terms involving $c$ sum to zero over $v$, since their
degree in these variables is at most four, less than
twice the number of $v$-coordinates. The remaining polynomial
has degree at most sixteen, less than $2n$, so its sum is
zero too. Choose zero representatives at the origin. It
contributes one, so a nonzero residue vector contributes
as well. Sharpness was shown in the introduction.
\end{proof}

\section{The two-point argument for primes at least seven}\label{lg:section}

Throughout this section $k=\mathbb F_p$ and $V$ is a finite-dimensional
$k$-vector space. A restriction that vanishes identically means the zero
polynomial. A zero is regular if its differential is nonzero. We assume
that $f$ is a quartic form on $V$ and that every $k$-zero of $f$ is
singular.

\begin{theorem}\label{lg:thm}
Suppose $p\geq 7$. At least one of the following conclusions holds.
\begin{enumerate}
\item The restriction of $f$ to a linear subspace of codimension at most
four vanishes identically.
\item For quadratic forms $Q,R$ over $k$ and $c,\alpha\in k^\times$ with
$-\alpha$ a nonsquare, we have
\[
                 f=c(Q^2+\alpha R^2).
\]
\end{enumerate}
The quadratic forms in the second conclusion may be dependent.
\end{theorem}

The second possibility is needed even if one allows equality in the
codimension bound. For example, the square of a nondegenerate quadratic
form in nine variables has only singular zeros, and every linear space
of zeros of the quadratic form is contained in its orthogonal complement.
Its dimension is therefore at most four.

\subsection{Preliminaries and a pair of zeros}\label{lg:pairsection}

We give the preliminary reductions for $p\geq 5$ so they will also be
available for the next section. We use the following elementary facts.
If a polynomial vanishes on a product of finite subsets of a field and
its degree in each variable is smaller than the size of the corresponding
subset, it vanishes identically. This follows by induction from the
univariate root bound. When the polynomial is homogeneous, it suffices to
establish a polynomial identity on a chart where one coordinate is $1$,
then homogenize.

Homogeneous polynomials of positive degrees with sum less than the number
of variables have a common nonzero $k$-zero. Indeed, the sum over all
vectors of $\prod_i(1-f_i^{p-1})$ counts their common zeros modulo $p$.
Every monomial in this product has at least one exponent less than $p-1$,
so its sum is zero in $k$. The origin accounts for one common zero.

A nonsingular binary quadratic form over $k$ represents every nonzero
scalar. In the split case use $xy$. In the nonsplit case the form is a
scalar multiple of the norm from the quadratic extension of $k$. The
norm is surjective by cyclicity of the multiplicative group of that
extension. Every nonzero scalar has $p+1$ preimages under the norm.
Consequently the two nonzero square classes occur on $(p+1)/2$
projective directions each in the nonsplit case, and $(p-1)/2$ each
in the split case. Every quadratic form of rank at least three contains
a hyperbolic plane. Indeed, on passage to the quotient by its radical,
the degree bound above gives a nonzero isotropic vector, which can be
paired with a dual vector and the latter adjusted to be isotropic.

For a zero $e$ define its quadratic term $q_e$ and radical $R_e$ by
\[
 f(te+x)=t^2q_e(x)+t b_e(x)+f(x),\qquad R_e=\operatorname{rad}(q_e).
\]
The quartic and cubic coefficients in $t$ vanish by singularity.
If $q_e(x)=0$, then $b_e(x)=0$, since otherwise we would have a simple
root in $t$. If in addition $f(x)=0$, the whole line consists of singular
zeros. Taking the differential with respect to $x$ and comparing the
coefficients of $t^2$ gives
\begin{equation}\label{lg:rad}
             f(x)=q_e(x)=0\quad\Longrightarrow\quad x\in R_e.
\end{equation}

\begin{lemma}\label{lg:pair}
Suppose $p\geq5$ and the first conclusion of Theorem~\ref{lg:thm}
fails. There are zeros $e,y$ with $q_e(y)\ne0$. If a prescribed zero
$e$ has $q_e$ containing a hyperbolic plane, we can take that $e$.
For every pair with $q_e(y)\ne0$, after a change of coordinates and
multiplication by a nonzero scalar, the form has the expression
\begin{equation}\label{lg:normal}
 f=t^2u^2+A(z)t^2+B(z)tu+C(z)u^2+D(z)t+E(z)u+G(z).
\end{equation}
Here $e,y$ are the first two coordinate vectors, $A,B,C$ are quadratic
forms, $D,E$ are cubic forms and $G$ is a quartic form.
\end{lemma}

\begin{proof}
For any two zeros $e,y$, we have $f(te+uy)=q_e(y)t^2u^2$. If all
these coefficients vanish, the zeros form a linear space. The restriction
to this space vanishes identically by interpolation. On a complement the
quartic form is anisotropic, so the complement has dimension at most
four, a contradiction.

Now fix $e$ as in the second assertion and suppose $q_e(y)=0$ for
every zero $y$. By \eqref{lg:rad} every zero is in $R_e$. For a zero $y$
independent of $e$, the plane spanned by $e,y$ consists entirely of
singular zeros. Thus
\[
 f(x+te+uy)=q_e(x)t^2+2b(x)tu+q_y(x)u^2+
              \text{terms of degree at most one in }t,u.
\]
Indeed the degree four and degree three parts in $t,u$ are the restriction
to that plane and its differential in the direction $x$. If $q_e(x)\ne0$,
this affine quadratic has no zero, because $q_e(x+te+uy)=q_e(x)$.
Its quadratic part must be degenerate, by completing the square and
using the binary representation property. Hence $q_e q_y=b^2$ at such
$x$. If $q_e(x)=0$ then $b(x)=0$, as otherwise some choice of $u$
gives a simple root in $t$. We have obtained a polynomial identity by
interpolation in degree four.

The quadratic form $q_e$ contains a hyperbolic plane, so it has no
repeated factor. Unique factorization gives $b=\lambda q_e$ and
$q_y=\lambda^2 q_e$ for some $\lambda\in k$. Thus $q_{y-\lambda e}=0$,
and then $b_{y-\lambda e}=0$ as well. It follows that $f$ is invariant
under translations by multiples of $y-\lambda e$. The zero set is now
the sum of $ke$ and the space of all such translation directions,
again a linear space, a contradiction.

Finally assign coordinates $t,u$ to $e,y$ and normalize the coefficient
of $t^2u^2$ to one. Singularity at the coordinate points eliminates
all terms divisible by $t^3$ or $u^3$. Adding linear forms in the other
coordinates to $t,u$ removes the terms of bidegrees $(1,2)$ and $(2,1)$
in $t,u$. This gives \eqref{lg:normal}.
\end{proof}

\subsection{Excluding hyperbolic planes for \texorpdfstring{\(p\geq7\)}{p >= 7}}

\begin{lemma}\label{lg:hyp}
Under the hypotheses of Lemma~\ref{lg:pair}, if $p\geq7$ then no
$q_e$ contains a hyperbolic plane.
\end{lemma}

\begin{proof}
Suppose otherwise. Choose the pair from Lemma~\ref{lg:pair} with this
$e$, so $q_e=u^2+A(z)$. Then $A$ represents a nonzero negative square.
Indeed, a nonradical isotropic vector of $q_e$ either has $u\ne0$,
or gives a nonradical isotropic vector of $A$ itself, in which case $A$
represents all scalars.

Choose $z$ with $A(z)=-1$ and suppress it in the notation. Taking
$u=\pm1$ shows that $B=D=0$, since an affine linear polynomial with
nonzero slope in $t$ has a simple root. Write $g(u)=Cu^2+Eu+G$.
Then $g(\pm1)\ne0$, since otherwise $2ut^2+g'(u)$ would have to vanish
for all $t$ at that value of $u$. Every root of $g$ in $k$ must be
multiple, by singularity at $t=0$. With $\chi$ the quadratic character
and $\sigma=-\chi(-1)$ we have
\[
 \chi(g(u))=\sigma\chi(u^2-1)\qquad(u\ne\pm1,\ g(u)\ne0).
\]
Indeed, a nonzero $t$ solving $(u^2-1)t^2+g(u)=0$ would be a simple
root. The right side takes both signs even after the removal of
one further value of $u$, by the count for the split binary form above.
Hence $g$ is neither constant nor a quadratic with a double root.
A linear polynomial has a simple root, so $g$ is an irreducible quadratic.

Put $m=(p-1)/2$, $r=\chi(g(1))$ and $s=\chi(g(-1))$. By evaluation on
$k$ and interpolation in degree $p-1$,
\begin{equation}\label{lg:characters}
 g(u)^m=\sigma(u^2-1)^m
 +r\bigl(1-(u-1)^{p-1}\bigr)+s\bigl(1-(u+1)^{p-1}\bigr).
\end{equation}
The leading coefficient gives $\chi(C)=\sigma-r-s$, so either
$r=s=\sigma$ or $r=-s$. Let $b=E/C$ and $c=G/C$. In $k$ we have
$m=-1/2$, and the coefficients of $u^{p-1-j}$ in $(u-1)^{p-1}$
and $(u+1)^{p-1}$ are $1$ and $(-1)^j$, respectively.

If $r=s=\sigma$ then $\chi(C)=-\sigma$. Comparing the next two
coefficients in \eqref{lg:characters} gives $b=0$ and
$c=1+2/m=-3$. The coefficient with $j=4$ gives
$-\binom m2 c^2=\binom m2-2$, or $14/8=0$, so $p=7$.
If $r=-s$ then $\chi(C)=\sigma$. Put $\varepsilon=r/\sigma$.
The coefficients with $j=1,2$ give $mb=-2\varepsilon$ and
$mc+\binom m2 b^2=-m$, hence $b=4\varepsilon$ and $c=11$.
The coefficient with $j=3$ gives
$m(m-1)bc+\binom m3 b^3=-2\varepsilon$, or
$13\varepsilon=-2\varepsilon$, which is impossible.

It remains to deal with $p=7$. Scaling $z$ to make $A=-1$ and then
undoing this scaling in the surviving case gives
\begin{equation}\label{lg:seven}
 -A(z)\in k^{\times2}\ \Longrightarrow\
 -C(z)\in k^{\times2},\quad B(z)=D(z)=E(z)=0,\quad G(z)=3A(z)C(z).
\end{equation}
The implication also holds with $A,C$ interchanged. If $A$ has rank
one then $-A=L^2$ for a nonzero linear form $L$. The polynomials
$B,D,E,G-3AC$ vanish identically by interpolation on $L=1$.
The restriction of $C$ to this chart takes at most three values, so it
is constant. Otherwise a restriction to an affine line would be a
nonconstant polynomial of degree at most two and take at least four
values. Thus $f$ depends only on $t,u,L$, a contradiction.

If $A$ has rank at least two, restrict $z$ to a plane on which $A$
is nondegenerate. We may choose $A=xy$ or $A=x^2-3y^2$, using norm
surjectivity in the second case. By \eqref{lg:seven} and its converse
the directions on which $-C$ and $-A$ are nonzero squares coincide.
For $C=ax^2+bxy+cy^2$ the complete list is
\[
\begin{array}{c|c|c}
 A & x/y\text{ for these directions} & (a,b,c),\ j\in\{1,2,4\}\\ \hline
 xy &3,5,6 &(0,j,0)\\
 x^2-3y^2 &1,3,4,6 &(j,0,4j).
\end{array}
\]
To reproduce the table, take all $7^3=343$ triples
$(a,b,c)\in\{0,\ldots,6\}^3$. Start a set with precisely the
$r\in\{0,\ldots,6\}$ for which $-(ar^2+br+c)$ reduces modulo
seven to $1,2$ or $4$. Adjoin $\infty$ if $-a$ reduces to
one of the same three values. Compare the resulting set,
including the test at infinity, with the middle column in each
row. In each case exactly the three triples indicated in the
last column pass.

Thus $C=jA$. On this plane $B$ has at least three projective roots,
so it vanishes. The cubics $D,E$ also vanish. In addition to the
directions in the table, they vanish where $A=C=0$, as is seen by
setting $u=0$ or $t=0$. This gives at least four roots for each cubic.

When $A$ is a nonzero square, $u^2+A$ has no roots. At every $u$ where
$Cu^2+G\ne0$ its character must equal that of $u^2+A$. A root of
$Cu^2+G$ would be double, forcing $G=0$, which is impossible since
$u^2+A$ takes both square classes even on $k^\times$. Interpolation
gives $(Cu^2+G)^3=(u^2+A)^3$, and coefficient comparison gives $G=AC$.
Combining this with \eqref{lg:seven}, we obtain
\[
                     G=j A^2(2-A^3)\qquad(A\ne0).
\]
For $A=xy$, take $y=1$. A polynomial of degree five would agree with
one of degree at most four at six points. For $A=x^2-3y^2$ on the
same chart, reduce the right side by $x^7=x$. The coefficient of $x^6$
is $-j\binom52(-3)^2\ne0$, contradicting interpolation at all seven
points. This proves the lemma.
\end{proof}

\subsection{Square classes on a line}\label{lg:line}

\begin{lemma}\label{lg:binary}
Let $p\geq5$. Suppose that a nonzero binary quartic $W$ takes all its
nonzero values in one square class and every rational projective root
is multiple. Then $W$ is a scalar in that class times the square of
a binary quadratic form.
\end{lemma}

\begin{proof}
If there is a rational root, divide out the square of its linear factor.
The remaining quadratic cannot have two distinct rational roots, since
at least one would have multiplicity one in $W$. A nonsplit quadratic
takes both square classes even after the removal of one direction. This
leaves a scalar times a square.

In the absence of rational roots, dehomogenize and divide by the leading
coefficient to obtain a monic quartic $w(x)$ taking only nonzero square
values. Let $m=(p-1)/2$ and $h=x^p-x$. Write $w^m-1=hP$. Differentiating
and reducing modulo $h$ gives $wP\equiv w'/2\pmod h$, since $h'=-1$.
Consequently
\[
       w^{m+1}=w+w'h/2+Th^2,\qquad \deg T\leq2.
\]
Apart from the top three powers of $x$, all terms have degree at most
$p+3$. With $U(s)=s^4w(1/s)$, this means
$U^{m+1}\equiv 1+a s+b s^2\pmod {s^{p-1}}$. Squaring and using
$U^p\equiv1\pmod {s^p}$ yields
$U\equiv(1+a s+b s^2)^2\pmod {s^{p-1}}$. For $p\geq7$ this is equality.
For $p=5$ we get $w=(x^2+a x+b)^2+c$. If $c\ne0$ then
$\{0,1,4\}\cap(\{1,4\}-c)$ has at most one element, as is seen by
substituting $c=1,2,3,4$. Yet $x^2+a x+b$ takes three values and its
square takes at least two. Thus $c=0$ as required.
\end{proof}

\subsection{Norm representations of the slices}\label{lg:slices}

The reduction in this subsection works for $p\geq5$ whenever the first
conclusion of Theorem~\ref{lg:thm} fails and no $q_e$ contains a
hyperbolic plane. Choose \eqref{lg:normal} by Lemma~\ref{lg:pair}.
Fix $\alpha\in k^\times$ with $-\alpha$ nonsquare. Since $u^2+A$
and $t^2+C$ contain no hyperbolic plane, we have
\begin{equation}\label{lg:abcd}
 A=\alpha L^2,\qquad C=\alpha M^2,\qquad
 D=2\alpha LP,\qquad E=2\alpha MQ
\end{equation}
for linear forms $L,M$ and quadratic forms $P,Q$.
Indeed, setting $u=0$ shows that $D$ vanishes wherever $L=0$,
which gives the required divisibility by interpolation. The argument for
$E$ is the same. When a linear form vanishes identically its associated
quadratic form can be taken to be zero.

\begin{lemma}\label{lg:slice}
For every fixed $z$ with $(L(z),M(z))\ne(0,0)$ there are
$\epsilon\in\{1,-1\}$ and $r,s\in k$ such that
\begin{equation}\label{lg:norm}
 f(t,u,z)=(tu+r)^2+\alpha(Lt+\epsilon Mu+s)^2.
\end{equation}
In particular, at that $z$,
\begin{equation}\label{lg:glue}
 r=B/2-\epsilon\alpha LM,\quad Ls=LP,\quad
 \epsilon Ms=MQ,\quad G=r^2+\alpha s^2.
\end{equation}
\end{lemma}

\begin{proof}
First suppose $L(z)\ne0$. In the polynomial $at^2+bt+c$ of
\eqref{lg:normal}, write
\[
 a=u^2+\alpha L^2,\qquad b=Bu+D,\qquad c=Cu^2+Eu+G.
\]
The discriminant $W=b^2-4ac$ takes no nonzero square value. At each
finite root of $W$ the leading coefficient $a$ is nonzero. Singularity
at the double root $t=-b/(2a)$ gives $W'=0$ by differentiation of
$4af=(2at+b)^2-W$. Homogenize $W$ to degree four in $u$ with an
extra variable. Its value at infinity is $-4C$, and if $C=0$ then
also $E=0$, so this root has multiplicity at least two.
Lemma~\ref{lg:binary} gives $W=-4\alpha S(u)^2$ for a polynomial
$S$ of degree at most two, including the case $W=0$.

Write $\lambda^2=-\alpha$ in the quadratic extension. Then
\[
 4af=(2at+b+2\lambda S)(2at+b-2\lambda S),\qquad
 a=(u+\lambda L)(u-\lambda L).
\]
The first factor of $4af$ is divisible by one of the two linear factors
of $a$, by primality and conjugacy. Dividing it by twice that linear
factor gives a polynomial with norm $f$, of the form
$(u\pm\lambda L)t+r_1 u+r_0$. Comparing the coefficients of $tu^2$
and $u^2$ in its norm gives $r_1+\overline{r_1}=0$ and
$r_1\overline{r_1}=C$. Taking the conjugate if necessary gives
\eqref{lg:norm}. When $L(z)=0$ but $M(z)\ne0$, exchange $t,u$ and
change the sign of the second square root if needed. Comparing coefficients
now gives \eqref{lg:glue}.
\end{proof}

\begin{lemma}\label{lg:one}
In this reduction, if either $L$ or $M$ vanishes identically, $f$ is a
norm as in the second conclusion of Theorem~\ref{lg:thm}.
\end{lemma}

\begin{proof}
If both vanish, write $f=(tu+B/2)^2+H(z)$ with $H=G-B^2/4$.
Setting $t=1$ shows that all nonzero values of $H$ belong to
$\alpha k^{\times2}$, since otherwise $f$ would have a simple root
in $u$. Every zero of $H$ is singular by taking $u=-B/2$.
If $H\ne0$, choose a direction where $H$ is nonzero as the first
coordinate, denoted $w$. Divide by its leading coefficient. For every
fixed value of the other coordinates the resulting monic quartic in
$w$ is a square by Lemma~\ref{lg:binary} applied after homogenization.
The linear and constant coefficients of the monic quadratic square root
are uniquely determined by the coefficients of $w^3,w^2$ in the quartic.
They are respectively a linear and a quadratic form in the other
coordinates. Interpolation in degree four gives the square identity
globally. Thus $H$ is $\alpha$ times a square, also when $H=0$.

If only $M$ is identically zero, \eqref{lg:glue} gives
$G=B^2/4+\alpha P^2$ on $L\ne0$. Interpolation on $L=1$ gives the
identity everywhere. Substitute in \eqref{lg:abcd}. The other case
follows by symmetry.
\end{proof}

\subsection{Gluing for \texorpdfstring{\(p\geq7\)}{p >= 7}}

\begin{proof}[Proof of Theorem~\ref{lg:thm}]
Assume the first conclusion fails. By Lemmas~\ref{lg:hyp}
and~\ref{lg:one} we may use \eqref{lg:abcd}--\eqref{lg:glue} with
both $L,M$ nonzero linear forms. On $LM\ne0$ we have $P^2=Q^2$.
This is a polynomial identity since $4<p-1$, using $L,M$ as coordinates
when independent, and just $L$ otherwise.

If $P\ne0$ choose a fixed sign $\epsilon$ with $Q=\epsilon P$. Put
\[
             J=G-(B/2-\epsilon\alpha LM)^2-\alpha P^2.
\]
By \eqref{lg:glue} it vanishes on $LMP\ne0$ and also where exactly
one of $L,M$ is zero. Thus $PJ$ vanishes on $L\ne0$. Since $6<p$,
interpolation on $L=1$ gives $PJ=0$, hence $J=0$. This yields the
global identity \eqref{lg:norm} with $s=P$ and
$r=B/2-\epsilon\alpha LM$.

It remains to handle $P=Q=0$. Set $H=G-B^2/4-\alpha^2L^2M^2$.
Where $(L,M)\ne(0,0)$ we have
\begin{equation}\label{lg:sign}
                    H=\pm\alpha BLM.
\end{equation}
If $L,M$ are independent, $H$ vanishes on $L=0,M\ne0$ and on
$M=0,L\ne0$. Interpolation gives $H=LMT$ for a quadratic form $T$.
The identity $T^2=\alpha^2B^2$ follows by interpolation on $LM\ne0$,
and unique factorization gives a fixed sign in \eqref{lg:sign}.

If $M=dL$ with $d\ne0$, on $L=1$ put $h=H|_{L=1}$ and
$b=(\alpha dB)|_{L=1}$. We have $h^2=b^2$ pointwise, with degrees
of $h,b$ at most four and two. For $p>8$ this gives a polynomial
identity. For $p=7$ it does so as well if the quartic part $h_4$ is
zero. Otherwise reduce $h^2-b^2$ by $x_i^7=x_i$ in the coordinates of
the chart. The result is the zero polynomial by interpolation.
Consequently every monomial of $h_4^2$ is divisible by some $x_i^7$,
so $h_4^2$ is a linear combination of monomials $x_i^7x_j$.
At least one partial derivative is nonzero since $7$ does not divide
eight. This derivative is a seventh power of a linear form and is
divisible by $h_4$. Thus $h_4$ is a scalar times the fourth power of a
linear form. Choose that linear form as coordinate $v$ and call the
remaining coordinates $w$.

For each $v$, the degree of $h$ in $w$ is at most three. Hence
$h(v,w)^2=b(v,w)^2$ is a polynomial identity in $w$, giving a fixed
sign for each $v$. If $b$ has any term involving $w$, the coefficient
$b_I(v)$ of some positive-degree $w$-monomial is a nonzero polynomial
of degree at most one. The corresponding $h_I(v)$ has degree at most
three. Interpolating $h_I^2=b_I^2$ fixes the sign for all but at most
one value of $v$. For this sign $h\mp b$ vanishes identically in $w$
at six or more values of $v$, hence vanishes identically. If $b$ is
independent of $w$, the same holds for $h$. Homogenizing would make
$f$ depend on only $t,u,L,v$, contrary to the failure of the first
conclusion.

We have obtained a fixed sign in \eqref{lg:sign} in every remaining case.
Substitution gives \eqref{lg:norm} with $s=0$. Restoring the scalar
used in Lemma~\ref{lg:pair} completes the proof.
\end{proof}
\section{The prime five}\label{five:section}

\begin{theorem}\label{five:thm}
The conclusions of Theorem~\ref{lg:thm} hold for $p=5$.
\end{theorem}

We continue to assume that every $k$-zero of the quartic form $f$ on $V$
is singular and that $f$ vanishes identically on no linear subspace of
codimension at most four. Here $k=\mathbb F_5$. Write
$S=\{1,4\}$ and $N=\{2,3\}$ for the nonzero squares and nonsquares.
Two parts of the argument require separate treatment. We first exclude
hyperbolic planes in $q_e$ for each zero $e$. We then show that the signs
in the slice representations can be chosen consistently.

\subsection{Restrictions to affine planes}

\begin{lemma}\label{five:table}
Fix $z$ in \eqref{lg:normal}, and use the letters $A,B,C,D,E,G$
for the six resulting field elements. Then the following statements hold.
\begin{enumerate}
\item If $A\in S$ then $B=D=0$ and $C\ne0$. In this case, if $C\in S$
then $E=0$ and $G\in\{0,3AC\}$. If $C\in N$ then $G=4AC$.
\item If $B=D=0$ and $A\in N$, then $E=0$, $C\notin S$ and $G=AC$.
\item If $B=D=E=0$, then $A\in S$ if and only if $C\in S$.
\item If $A=B=C=0$, then $D=E=0$ and $G\notin S$.
\end{enumerate}
\end{lemma}

\begin{proof}
Singularity of the zeros implies that both partial derivatives of the
affine polynomial in $t,u$ vanish at every zero in $k^2$.
Among the $5^6$ coefficient tuples, precisely $335$ satisfy this
necessary condition. Checking the four assertions on those tuples proves
the lemma. The full enumeration and the verification used below are
specified in Section~\ref{five:check}.
\end{proof}

\begin{lemma}\label{five:rank}
In \eqref{lg:normal}, the rank of $A$ is at most two.
\end{lemma}

\begin{proof}
If the rank is at least three, restrict $z$ to a three-dimensional
subspace on which $A$ is nondegenerate. On splitting off a hyperbolic
plane and scaling the last coordinate, write
\[
                 A=xy+d w^2,\qquad d\in\{1,2\}.
\]
All the following calculations are on this subspace. For each $d$
the evaluations at the projective points where $A\in S$ determine
a quadratic form uniquely and also determine a cubic form uniquely.
The same is true on the set where $A\in N$. These four injectivity
tests for each $d$ are included in Section~\ref{five:check}.
Part 1 of Lemma~\ref{five:table} therefore gives $B=D=0$, and
part 2 gives $E=0$. By part 3 the directions on which $C$ takes
nonzero square values are exactly those on which $A$ does so.
Of the $5^6$ ternary quadratic forms, just $C=jA$ with $j\in S$
meet this requirement.

Put $g=G/j$ and $H=g-A^2$. Part 2 of Lemma~\ref{five:table} gives
$H=0$ where $A\in N$. Parts 1 and 4 give $g\in\{0,3\}$ where
$A\in S$, and $g\notin S$ where $A=0$. Moreover, every zero of
$g$ is singular, since $f(0,0,z)=G(z)$. The enumeration in
Section~\ref{five:check} gives the following counts.
\[
\begin{array}{c|r|r|r|r}
 d&\# C&\# H\text{ in the kernel}&
 \text{after the value tests}&\text{after the derivative tests}\\ \hline
 1&2&3125&6&0\\
 2&2&1&0&0
\end{array}
\]
Here one search over $H$ covers both $j$, since the conditions on
$g$ are independent of $j$. The last column proves the contradiction.
\end{proof}

\subsection{Details of the two finite checks}\label{five:check}

We give the algorithm explicitly. All arithmetic in the pseudocode
below is in $k$, except for integer counts and exponents. In the first
check no tuple is discarded without finding a zero with a nonzero
partial derivative.
\begin{verbatim}
count = 0
for (A,B,C,D,E,G) in k^6:
    keep = true
    for (t,u) in k^2:
        f  = t^2*u^2 + A*t^2 + B*t*u + C*u^2 + D*t + E*u + G
        ft = 2*t*u^2 + 2*A*t + B*u + D
        fu = 2*u*t^2 + 2*C*u + B*t + E
        if f == 0 and (ft,fu) != (0,0):
            keep = false
            break
    if keep:
        count += 1
        assert all four statements of the affine-plane lemma
assert count == 335
\end{verbatim}

For the second check let $\mathcal P$ consist of
$(1,y,w)$ for $y,w\in k$, $(0,1,w)$ for $w\in k$, and $(0,0,1)$.
These $31$ representatives cover every nonzero vector up to scaling.
Scaling preserves the square class of a quadratic value, the value of
a quartic, and vanishing of the derivatives of a homogeneous polynomial.
For degree $m$, let $E_m(T)$ be the matrix whose rows are indexed by
$T\subseteq\mathcal P$ and whose columns are the evaluations of
$x^iy^jw^{m-i-j}$ for $0\le i\le m$, $0\le j\le m-i$.
Every kernel in the algorithm is computed by row reduction over $k$.
Select pivots from left to right, normalize each pivot and clear its
column in the remaining rows and all previous rows. Iterate through all
assignments of field elements to the free columns and solve for the pivot
coordinates. Elementary row operations preserve the kernel and each
assignment has a unique completion. Thus this enumeration includes all
polynomials satisfying the indicated linear constraints.
\begin{verbatim}
for d in (1,2):
    A = x*y + d*w^2
    PS = {z in P : A(z) in S}
    PN = {z in P : A(z) in N}
    for T in (PS,PN):
        for m in (2,3):
            assert kernel(E_m(T)) contains only zero
    candidates = empty set
    for C in all 5^6 homogeneous ternary quadratic forms:
        if {z in P : C(z) in S} == PS:
            insert C into candidates
    assert candidates == {A,4*A}
    for H in kernel(E_4(PN)):
        g = H + A^2
        if some z in PS has g(z) outside {0,3}: continue
        if some z in P has A(z) == 0 and g(z) in S: continue
        assert some z=(x,y,w) in P satisfies
           g(z) == 0 and grad(H)(z) + 2*A(z)*(y,x,2*d*w) != (0,0,0)
\end{verbatim}
Here \texttt{P} denotes $\mathcal P$. Derivatives of the columns are
computed by the ordinary monomial rule. The first two tests on $g$
are exactly the value tests counted in Lemma~\ref{five:rank}, and the
last assertion accounts for the zero entries in the last column.

\subsection{Low-rank quadratic terms}

\begin{lemma}\label{five:hyp}
For every zero $e$, the quadratic form $q_e$ contains no hyperbolic plane.
\end{lemma}

\begin{proof}
Suppose $q_e$ contains a hyperbolic plane. Choose a pair as in
Lemma~\ref{lg:pair} with this $e$. As in the first paragraph of the
proof of Lemma~\ref{lg:hyp}, $A$ represents a nonzero negative square.
Since $-1$ is a square in $k$, $A$ takes a value in $S$.
Write $U=\operatorname{rad}(A)$ and $r=\operatorname{rank}A$.
Lemma~\ref{five:rank} gives $1\le r\le2$.

The vectors $z$ with $A(z)\in S$ span the whole space of $z$.
In rank one this is the complement of $U$. In rank two there are at
least two such directions modulo $U$ by the binary counts in
Section~\ref{lg:pairsection}. Every representative of either direction
can be translated by $U$ without changing its value.

For each such $z$, part 1 of Lemma~\ref{five:table} shows that $C$
never vanishes on $z+U$. Thus $C|_U$ has rank at most one, since
otherwise completing the square on a nondegenerate binary subspace
would give a zero. Let $U_0=\operatorname{rad}(C|_U)$, of codimension
at most $r+1$ in the space of $z$. For $v\in U_0$ the polynomial
$C(z+av)$ in $a$ is at most linear with no root, so is constant.
By the spanning assertion this gives $U_0\subseteq\operatorname{rad}(C)$.
Also $B|_U=0$, by comparing leading coefficients on the lines in $z+U$
where $B$ vanishes by part 1 of the same lemma.

If some such $z$ satisfies $C(z)\in N$, then $G$ is constant on
$z+U_0$ with value $4A(z)C(z)$. Comparing leading coefficients on
lines gives $G|_{U_0}=0$. Since $A=B=C=0$ on $U_0$, part 4 of
Lemma~\ref{five:table} gives $E=0$ there. Taking $t=0$ and $z\in U_0$
now gives a space of zeros of codimension at most $r+2\le4$.
The restriction vanishes identically by interpolation, a contradiction.

We are left with $C(z)\in S$ whenever $A(z)\in S$. This implies
$C|_U=0$, since otherwise the restriction to some line in $z+U$ would
be a nonconstant quadratic taking three values. Thus $U=U_0$.
Fix $z$ with $A(z)\in S$ and put $\lambda=3A(z)C(z)\in N$.
For each $v\in U$ the polynomial $g_v(a)=G(z+av)$ takes values
in $\{0,\lambda\}$. Each root is multiple by singularity of the zero
$(0,0,z+av)$ of $f$. If $G(v)\ne0$, then $g_v$ has degree four,
so cannot equal $\lambda$ at all five points. Its number $m$ of roots
is one or two. Summation in $k$ gives
\[
             -G(v)=\sum_{a\in k}g_v(a)=-m\lambda.
\]
By part 4 of Lemma~\ref{five:table}, $G(v)\notin S$. As $2\lambda\in S$,
we must have $m=1$. Thus $G|_U$ only takes values in $\{0,\lambda\}$.

Its zeros form a linear subspace. Indeed for two such zeros $v,w$ the
polynomial $G(v+aw)$ has degree at most three, so its sum over $a$ is
zero. The number of nonzero values is a multiple of five and one value
is zero, proving the assertion. If the subspace had codimension at
least two in $U$, choose a two-dimensional subspace of a complement.
On this plane $G$ would equal $\lambda$ away from the origin, contradicting
the zero sum of a polynomial of degree four in two variables over $k$.
Hence at most one further linear constraint inside $U$ suffices to make
$G=0$. Taking also $t=0$ and using $E|_U=0$ gives a space on which
$f$ vanishes identically of codimension at most $r+2\le4$. This again
contradicts the hypothesis.
\end{proof}

\subsection{Gluing when the linear forms are independent}

Apply Section~\ref{lg:slices} using Lemma~\ref{five:hyp}.
By Lemma~\ref{lg:one} we need only consider nonzero linear forms
$L,M$ in \eqref{lg:abcd}. We use repeatedly the following observation.
If $L=M=G=0$ on a subspace of codimension at most three in the space
of $z$, then also taking $t=0$ gives a subspace of codimension at most
four on which $f$ vanishes identically, a contradiction.

\begin{lemma}\label{five:ind}
If $L,M$ are independent, the representation \eqref{lg:norm} holds
globally with a fixed sign and with $r,s$ quadratic forms in $z$.
\end{lemma}

\begin{proof}
Use $L,M$ and additional coordinates $v$ as variables. On $LM\ne0$
we have $P^2=Q^2$ by \eqref{lg:glue}. On each of the four slices
$L=1,M=x$ with $x\ne0$ this is a polynomial identity in $v$, by
interpolation in degree four. Dividing by $x^4-1$ on this chart,
the quotient is constant by total degree. Homogenization gives
\[
                P^2-Q^2=c(L^4-M^4)
\]
for some $c\in k$. If $c\ne0$, then $(P-Q)(P+Q)$ is a product of
linear forms in $L,M$ alone, so both $P,Q$ depend only on $L,M$.

Set $J=G-B^2/4-\alpha P^2-\alpha^2L^2M^2$. Equation~\eqref{lg:glue}
gives $J=0$ at $M=0,L\ne0$, and $J=\alpha c M^4$ at $L=0,M\ne0$.
Interpolating on each coordinate hyperplane gives
\[
                 J=\alpha c M^4+LM T
\]
for a quadratic form $T$. On $L=1,M=x\ne0$ we have
\begin{equation}\label{five:eq}
                    T+\alpha c x^3=\pm\alpha B.
\end{equation}
For each such $x$ this is a fixed-sign identity in $v$, since after
squaring we have a polynomial identity by interpolation in degree four,
and the polynomial ring is an integral domain.

If $B|_{L=M=0}\ne0$, the quadratic terms in $v$ in \eqref{five:eq}
fix the sign independently of $x$. Setting $v=0$ and comparing the
cubic coefficient in an identity valid at all four nonzero $x$ gives
$c=0$. Interpolation then gives $T=\pm\alpha B$ globally. If $P\ne0$,
write $Q=\epsilon P$ and choose $x\ne0$ with $P(1,x,v)$ a nonzero
polynomial. Such a choice exists by the degree bound in $x$.
On this slice \eqref{lg:glue} gives $P(T+\epsilon\alpha B)=0$,
an identity in $v$ of degree at most four. Since $B$ has a nonzero
quadratic part in $v$, this fixes $T=-\epsilon\alpha B$ globally.
If $P=0$ then $Q=0$ and we take the sign matching $T$.

If $B|_{L=M=0}=0$, we must have $P|_{L=M=0}\ne0$. Otherwise the
formula for $J$ gives $G=0$ on $L=M=0$, already excluded.
Thus $c=0$, and we choose $\epsilon$ with $Q=\epsilon P$.
For every $x\ne0$, $P(1,x,v)$ is a nonzero polynomial and again
$P(T+\epsilon\alpha B)=0$ holds identically on that slice. All four
slices together give $T=-\epsilon\alpha B$ by interpolation.
In both cases $G=(B/2-\epsilon\alpha LM)^2+\alpha P^2$.
Substituting in \eqref{lg:abcd} proves the lemma.
\end{proof}

\subsection{Gluing when the linear forms are proportional}

Suppose $M=dL$ with $d\ne0$. Use coordinates $v$ on the chart $L=1$.
Now $P^2=Q^2$ on this chart by \eqref{lg:glue}, hence globally by
interpolation in degree four. Write $Q=\epsilon P$ and put
\[
 J=G-B^2/4-\alpha P^2-\alpha^2L^2M^2,\qquad
 h=J|_{L=1},\quad b=(\alpha d B)|_{L=1},\quad q=P|_{L=1}.
\]
Equation~\eqref{lg:glue} gives $h^2=b^2$ pointwise. Subscripts on
polynomials in $v$ will denote homogeneous parts.

\begin{lemma}\label{five:nonzero}
If $P\ne0$, then $h=-\epsilon b$ identically.
\end{lemma}

\begin{proof}
On $q\ne0$ the sign in \eqref{lg:glue} is forced, so
$K=h+\epsilon b$ satisfies the pointwise identities
\begin{equation}\label{five:support}
           qK=0,\qquad K(K-2\epsilon b)=0.
\end{equation}
Suppose $K\ne0$. We will find a subspace of codimension at most two in
the $v$-space on which $q_2,K_4,b_2$ vanish. There $P,B,J$ vanish on
setting $L=0$, and hence $G=0$ as well. This is the contradiction
preceding Lemma~\ref{five:ind}.

We first record a root bound. A nonzero polynomial of total degree
$D<5$ in $m\ge1$ variables has at most $D5^{m-1}$ zeros.
Induct on $m$. If the degree in the last variable is $j$, its leading
coefficient vanishes on at most $(D-j)5^{m-2}$ of the lines parallel
to that variable and all remaining lines have at most $j$ roots.
The base case is the univariate root bound. Thus a nonzero polynomial
of degree at most three has support of size at least $2\cdot5^{m-1}$.
If $q_2$ has rank at least two, the number of zeros of $q$ is strictly
less than this. Indeed, complete the square in two nondegenerate
coordinates. Each binary fibre has at most nine points by the counts for
$xy$ and the nonsplit norm.

Suppose $q_2$ has rank at least three. The bound just proved gives
$K_4\ne0$. Reducing $qK$ by $v_i^5=v_i$ must give the zero polynomial
by interpolation. Hence $q_2K_4$ is in the ideal generated by the
$v_i^5$. Its degree is six, so every second derivative is zero.
The quadratic $q_2$ is irreducible by its rank. Reduce the matrix of
second derivatives modulo $q_2$ and pass to the fraction field of the
resulting domain. We get
\[
 K_4\nabla^2 q_2+
 \nabla q_2\,\nabla K_4^{\mathrm{T}}+
 \nabla K_4\,\nabla q_2^{\mathrm{T}}=0.
\]
The last two matrices have total rank at most two, so $q_2$ divides
$K_4$. Write $K_4=q_2 T$. The Hessian of $q_2^2T$ modulo $q_2$ now
gives $2T\nabla q_2\,\nabla q_2^{\mathrm{T}}=0$, so $q_2$ divides $T$.
Thus $q_2K_4$ is a nonzero scalar multiple of $q_2^3$. This contradicts
the vanishing of all its second derivatives. Indeed, diagonalization
exhibits a nonzero term $v_i^4v_j^2$ for two distinct nonzero
diagonal coefficients, whose second derivative in $v_j$ is nonzero.

We have proved $\operatorname{rank}q_2\le2$. If the linear part of $q$
is nonzero on the radical of $q_2$, use affine coordinates with
$q=y+q_2(x)$ and call the remaining coordinates $w$. For each fixed
$x,w$ the support condition and interpolation in $y$ give
\[
            K=c(x,w)\bigl(1-(y+q_2(x))^4\bigr).
\]
Comparing the coefficient of $y^4$ makes $c$ a nonzero constant.
Comparing the coefficient of $y^3$ forces $q_2=0$, since that coefficient
on the left has degree at most one. Now $K$ depends only on $y$ and
is a nonzero constant on $y=0$. By \eqref{five:support} the restriction
of $b$ to this hyperplane is constant. Its parallel linear subspace
therefore annihilates the three required highest parts.

Otherwise complete the square so that $q$ depends only on
$r=\operatorname{rank}q_2$ coordinates $x$. If $r=0$ then $q$ is a
nonzero constant, contradicting \eqref{five:support}. Write the other
coordinates as $w$ and expand $K=\sum_I K_I(x)w^I$. Each coefficient
is supported on $q=0$ by interpolation in $w$.
If $r=2$, the root bound above forces $K_I=0$ whenever $|I|\ge1$.
If $r=1$, each nonzero $K_I$ has at least three distinct zeros, so
$|I|\le1$ by total degree. In both cases $K$ has degree at most one
in $w$. Fix $x$ where it is nonzero as a polynomial in $w$.
The second relation in \eqref{five:support} is now a polynomial
identity in $w$ of degree at most three. Hence $2\epsilon b=K$ on this
slice. The pure quadratic part of $b$ in $w$ vanishes, as does the pure
quartic part of $K$ in $w$. The free $w$-directions give the desired
subspace of codimension at most two, since translation in completing
the square does not affect the highest homogeneous parts.
\end{proof}

\begin{lemma}\label{five:zero}
If $P=0$, then $h=b$ or $h=-b$ as a polynomial identity.
\end{lemma}

\begin{proof}
Here $Q=0$. Setting $L=0$ in \eqref{lg:normal} gives
\[
        f=(tu+B_0/2)^2+h_4(v),\qquad B_0=B|_{L=0}.
\]
As in the first paragraph of the proof of Lemma~\ref{lg:one},
$h_4=\alpha R^2$ for a quadratic form $R$. Reducing $h^2-b^2$ by
$v_i^5=v_i$ shows that $h_4^2=\alpha^2R^4$ belongs to the ideal
generated by the $v_i^5$. This ideal is preserved by linear coordinate
changes, since the fifth power of a linear form is a linear combination
of fifth powers. If $R$ had rank at least two, diagonalization would
give a nonzero term $v_i^4v_j^4$ in $R^4$ with coefficient $\binom42$
times the product of the squares of two nonzero diagonal coefficients.
This is impossible in the ideal.

If $h_4\ne0$, choose a coordinate $x$ on which $h_4$ alone depends.
Write $v'$ for the other coordinates. If $h_4=0$, omit $x$ and
use $v'=v$. On setting $x=0$ when present, $h$ has degree at most three.
Its pure cubic part $U$ in $v'$ satisfies $U^2\in(v_i'{}^5)_i$ by the
same reduction. If $U\ne0$, then $U^2$ is a linear combination of
$v_i'{}^5v_j'$, and since its degree is six it has a nonzero partial
derivative. This derivative is a fifth power of a linear form and is
divisible by $U$. Thus $U$ is a scalar times the cube of a coordinate $y$.

We have selected at most two special coordinates $x,y$. Denote the
others by $w$. For each fixed choice of the special coordinates, $h$
has degree at most two in $w$, so $h^2=b^2$ is a polynomial identity
in $w$. If $b$ has a nonzero pure quadratic term in $w$, the corresponding
coefficient of $h$ has degree at most one in the special coordinates,
since the quartic part involves only $x$. Its values lie in a set of two
opposite nonzero scalars. It must be constant, fixing the sign on every
slice. Interpolation then gives a global identity.
Otherwise, on the subspace where the special coordinates vanish, both
$b_2$ and $h_4$ vanish. Also imposing $L=0$ yields $L=M=G=0$ in
codimension at most three in the space of $z$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{five:thm}]
By Lemma~\ref{five:hyp} the reduction in Section~\ref{lg:slices}
applies. Lemmas~\ref{lg:one} and~\ref{five:ind} handle zero or
independent linear forms. For proportional nonzero forms,
Lemmas~\ref{five:nonzero} and~\ref{five:zero} give
$h=-\epsilon b$ with a fixed sign satisfying $Q=\epsilon P$.
Homogenization on $L=1$ therefore gives
$G=(B/2-\epsilon\alpha LM)^2+\alpha P^2$.
Using \eqref{lg:abcd}, we obtain \eqref{lg:norm} globally with
$r=B/2-\epsilon\alpha LM$ and $s=P$. Finally restore the scalar in
Lemma~\ref{lg:pair}.
\end{proof}
\section{Affine slices over the field of three elements}\label{af:section}

We use $k=\mathbb F_3$ throughout this section. A quartic can be
a square on every line through a point without being a square
polynomial. The following argument identifies precisely the extra
term which matters here.

For a polynomial function on $k^a$, its reduced representative has
individual exponents at most two. It is unique by successive
univariate interpolation. Reduction by $X_i^3=X_i$ cannot increase
total degree. In particular a homogeneous cubic zero as a function
is zero as a polynomial. A homogeneous quartic zero as a function
has the form
\begin{equation}\label{af:alternating}
 \sum_{i<j} b_{ij}(X_i^3 X_j-X_i X_j^3).
\end{equation}
Indeed the only collisions among reductions of quartic monomials
are the pairs displayed here. Its gradient on rational points is
given by an alternating matrix acting on the input. A nonzero such
matrix has rank at least two.

\begin{lemma}\label{af:positive}
Let a homogeneous quartic $H$ take values in $\{0,1\}$, and suppose
all its rational zeros are singular. Then $H$ is a square of a
quadratic form as a polynomial.
\end{lemma}

\begin{proof}
First take two variables. If there are two distinct rational
projective zeros, each is double, so the assertion follows by
using those directions as axes. With three or more the form is
zero. With a unique zero at $[1:0]$, one has
$H=Y^2(aX^2+bXY+cY^2)$, and evaluation at $(t,1)$ gives
$a=b=0$, $c=1$. In the absence of zeros the four projective
values are all $1$. By \eqref{af:alternating} there are just
three possible quartics with these values. They are the squares
of $X^2+Y^2$ and $X^2\pm XY-Y^2$.

If $H$ vanishes everywhere, singularity and
\eqref{af:alternating} give $H=0$. Otherwise choose $e$ with
$H(e)=1$ and write on a complement
\[
 H(te+w)=t^4+B(w)t^3+C(w)t^2+D(w)t+E(w).
\]
The binary result for each $w$ fixes the monic square root as
$t^2+a(w)t+b(w)$, where $2a=B$, $2b=C-a^2$. Thus $H$ equals
$Q^2$ as a function, with $Q$ this single quadratic form.
The alternating matrix of $H-Q^2$ kills every zero of $Q$.
If the nondegenerate quotient of $Q$ is isotropic, those zeros
span the space. Indeed, after splitting off $xy$ in
$xy+Q'(v)$, the vectors $(1,-Q'(v),v)$ together with the two
coordinate axes suffice. If the quotient is anisotropic, it has
dimension at most two by Chevalley--Warning. The matrix kills
the radical, so in adapted coordinates $H$ itself descends to
this quotient. Apply the one- or two-variable result there.
\end{proof}

\begin{lemma}\label{af:slice}
Let $P$ be a polynomial of degree at most four on an affine
$k$-space. Suppose $P$ takes values in $\{0,1\}$, has a zero,
and at every zero the linear term vanishes and the quadratic
term is a square of a linear form, possibly zero. After choosing
a zero as origin, either $P$ is the square of a polynomial of
degree at most two, or there are independent linear forms $L,T$
and $b\in k$ such that
\begin{equation}\label{af:exception}
 P=L^2+T^4-L^2T^2+b(L^3T-LT^3).
\end{equation}
These are identities of polynomials.
\end{lemma}

\begin{proof}
Write $P=L^2+C+H$ with $C,H$ homogeneous of degrees three and
four. On a line through the origin put
$P(tv)=a t^2+c t^3+h t^4$. If neither $1$ nor $-1$ is a zero,
then $a+h=1$, $c=0$. If one is a zero, the derivative there
gives $h=a$, and the value then gives $c=\pm a$.
Since $a\in\{0,1\}$, it follows that $h\in\{0,1\}$ and
$c^2=ah$.

If $L=0$, the cubic vanishes identically and
Lemma~\ref{af:positive} applies. Otherwise the cubic vanishes on
$L=0$, hence $C=-LD$ with $D$ homogeneous quadratic.
Put $E=H-D^2$. Then $P=(L+D)^2+E$. For $L(v)\ne0$ one has
$E(v)=0$. Moreover if $D(v)\ne0$ too, some nonzero multiple of
$v$ kills $L+D$ and hence is a zero of $P$. Homogeneity implies
$dE(v)=0$. For $L(v)=H(v)=0$, both $v$ and $-v$ are zeros of $P$.
Their derivatives imply $dH(v)=dC(v)=0$, hence also $D(v)=0$
and $dE(v)=0$.

As a function, $E$ thus takes values in $\{0,1\}$ and is
supported on $L=0$. In coordinates beginning with $L$ its
reduced representative is $(1-L^2)$ times a polynomial in
the other coordinates of degree at most two. The latter is
even, vanishes at zero and takes only the values $0,1$.
A quadratic form with those values is a square of a linear
form, by diagonalization. Write this square as $T^2$.

If $T=0$, then $E$ is of type \eqref{af:alternating}. For $D=0$
its gradient vanishes on $L=0$. For $D\ne0$, the gradient
vanishes on the points $L=1$, $D\ne0$. These points span
a linear subspace of codimension at most one. To see this,
the restriction of $D$ to $L=1$ is a nonzero polynomial of
degree at most two by homogeneity and interpolation. Its
support cannot lie in an affine subspace of codimension two,
since in adapted affine coordinates this would require the
two factors $(1-X_1^2)(1-X_2^2)$ in its reduced representative.
Taking the linear span of an affine set in $L=1$ increases
dimension by one. In either case the alternating matrix is
zero, proving $P=(L+D)^2$.

Now take $T\ne0$. On $L=0$, $T\ne0$ we have $E=1$, so $D=0$
there. Restriction to $L=0$ and homogenization from the chart
$T=1$ imply $D=LM$ for some linear $M$. The quartic
$E-(T^4-L^2T^2)$ is of type \eqref{af:alternating}. Its matrix
kills $L=T=0$, since there $D=H=0$ and $dE=0$. Hence the
difference is $b(L^3T-LT^3)$. On $L=1$ the partial derivative
of $E$ with respect to $T$ has value $-T+b$. If $M\ne0$,
the points $L=1$, $M\ne0$ realize at least two different
values of $T$. At all those points $dE=0$, a contradiction.
Thus $D=0$, proving \eqref{af:exception}.
\end{proof}

\begin{lemma}\label{af:missing}
Let $J$ be a polynomial of degree at most four with constant
value $1$ on $k^a$. Write $J_4$ for its top homogeneous part
of degree four, allowing zero. Its values agree with those of
a quadratic form $D$. If $B$ is a quadratic form with
$B(v)=0$ whenever $D(v)=-1$, the following alternatives hold:
\begin{enumerate}
\item $D=L^2$ for a linear form $L$, possibly zero;
\item $1\le\operatorname{rank}D\le3$ and $B$ is zero on the
radical of $D$;
\item $\operatorname{rank}D\ge4$ and $B=0$.
\end{enumerate}
In particular, $B^2+J_4$ cannot be anisotropic in four or more
variables.
\end{lemma}

\begin{proof}
No reduced quartic monomial of $J_4$ can be cancelled by the
lower terms, so $J_4$ is a sum of monomials $X_i^3 X_j$
(including $i=j$), giving $D$. If $D$ never takes $-1$, it
is a square as above. Otherwise choose $v$ with $D(v)=-1$.
For every radical vector $u$ the quadratic $B(v+tu)$
vanishes for all $t$, giving $B(u)=0$.

For rank at least four, restrict to a nondegenerate
four-dimensional coordinate subspace. The form is equivalent
to $x^2+y^2+z^2\pm w^2$, since a pair of equal diagonal signs
can be reversed. With the plus sign the level $-1$ contains
all vectors of support two. Varying signs kills the mixed
coefficients of $B$ and each pair of diagonal coefficients
sums to zero. With the minus sign use the last axis, all
two-element supports in the first three coordinates and
all full supports. These give the same conclusion $B=0$.
All nondegenerate coordinates are covered by such subspaces.
Adding arbitrary radical vectors to the level $-1$ shows the
mixed coefficients with the radical also vanish, because the
level spans each four-dimensional subspace.

Finally in the first case $B$ has a nonzero zero in $L=0$
if $a\ge4$. In the second case the radical is nontrivial, and
in the third case $D$ has a nonzero zero. Each gives a zero
of $B^2+J_4$.
\end{proof}
\section{The largest tangent ranks over the field of three elements}
\label{four:section}

In this and the following sections $k=\mathbb F_3$. The zeros
under discussion are rational zeros, and all are assumed singular.
We first bound the rank of every $q_e$, and then deal with the
boundary case of that bound.

\begin{lemma}\label{four:cubic}
If $Q$ is a quadratic form of rank at least five and a homogeneous
cubic $C$ vanishes at the rational zeros of $Q$, then $C=QL$
for a linear form $L$.
\end{lemma}

\begin{proof}
Diagonalize $Q=\sum a_i x_i^2$ with $a_i\in\{0,1,-1\}$.
Decompose the cubic as
\[
 C=\sum_{i<j<l}c_{ijl}x_ix_jx_l
       +\sum_i x_i\sum_j b_{ij}x_j^2.
\]
For a fixed vector of squares $t_i=x_i^2$, the characters of
independent sign changes separate the displayed summands
indexed by a triple or a singleton. Every triple can occur in
the support of a zero: two remaining nonzero coefficients
already give all of $k$ as their two bits range over $\{0,1\}$.
Thus every $c_{ijl}$ vanishes.

Fix $i$ and take $t_i=1$. The other bits satisfying
$a_i+\sum_{j\ne i}a_jt_j=0$ affinely span that hyperplane.
Indeed coordinates with zero coefficient are free.
Complementing the bits with negative coefficient reduces
the condition on the $r\ge4$ remaining bits to a fixed weight
modulo three. Choose weight one, two, or three in that class.
The differences of the corresponding bit vectors include
all $e_j-e_l$. This proves the assertion. Consequently
$b_{ii}+\sum_{j\ne i}b_{ij}t_j$ is a scalar multiple of
$a_i+\sum_{j\ne i}a_jt_j$. Restoring $t_i$ gives the result.
\end{proof}

\begin{proposition}\label{four:main}
Every tangent form has rank at most four. If $q_e$ has rank
four, $f$ vanishes identically on $R_e$.
\end{proposition}

\begin{proof}
Take $e$ as the first axis and write
\[
 f(s,v)=s^2 Q(v)+sC(v)+U(v).
\]
The cubic $C$ vanishes at the zeros of $Q$ by the simple
linear root test. If $Q$ divides $C$, a linear shear in $s$
gives $f=s^2 Q+U'$.
Every zero in the chart $s=1$ has $Q=0$ by the $s$-derivative.
Comparing gradients for $s=0,1$ then gives $dQ=0$.
On a nondegenerate complement for $Q$,
$1-(Q+U')^2$ is therefore the indicator of the origin.
In $r$ variables this indicator has reduced degree $2r$,
as its reduced representative is $\prod(1-x_i^2)$.
The degree bound $2r\le8$ and Lemma~\ref{four:cubic}
exclude rank greater than four.

Suppose $Q$ has rank four and the restriction to $R_e$ is
nonzero. If it vanished as a function, singularity and
\eqref{af:alternating} would make it zero as a polynomial.
Thus choose one radical direction with nonzero value of $U$.
Restrict to the six variables consisting of $s$, a nondegenerate
complement $v=(x,y,z,w)$ and the chosen radical direction $b$.
Scale so that $[b^4]f=1$. Diagonalization, with pairs of signs
reversed as necessary, gives
\[
 q=x^2+y^2+z^2\pm w^2.
\]
The four-dimensional cone $q=0$ spans the space, and its
vanishing quadratics are multiples of $q$. For the plus
sign its nonzero supports have size three. For the minus sign
they are the first three coordinates, or one of the first
three paired with the last. Independent sign changes remove
all mixed terms, and the diagonal sums on these supports give
the assertions. It follows that the cubic in $(v,b)$ has no
$b^3$ or $b^2$ term, and its $b$ coefficient is a multiple of
$q$, by evaluating successively on the radical and on $q=0$.

For the remaining cubic in $v$, repeat the sign decomposition
in Lemma~\ref{four:cubic}. With the plus sign all triple
coefficients vanish, and for each singleton $i$ any other two
indices can accompany $i$. Hence its diagonal vector is a
multiple of that of $q$. With the minus sign the only triple
monomials left are $xyw,xzw,yzw$. The singleton $w$ gives
a multiple of $wq$. For the singleton $x$ the relations are
$b_{xx}+b_{xy}+b_{xz}=b_{xx}+b_{xw}=0$, and cyclically for
$y,z$. A linear shear in $s$ thus leaves either $C=0$ or the
minus sign and a nonzero linear combination $C$ of
\begin{equation}\label{four:forms}
 x(y^2-z^2),\quad y(z^2-x^2),\quad z(x^2-y^2),\quad
 xyw,\quad xzw,\quad yzw.
\end{equation}
The coefficient of $b^4$ stays $1$. If $C=0$, the same chart
$s=1$ now has just the origin as a zero in five variables,
which cannot have an indicator of degree at most eight.

For the remaining case shear $b$ by a linear form in $v$
to remove the $b^3$ term, obtaining
\[
 f=s^2q+sC+R(v)+bB(v)+b^2 A(v)+b^4.
\]
Fix $v$ with $q\ne0$. Center $s$ at $qC$, giving
$f=q(s-qC)^2+P(b)$, where
\[
 P(b)=b^4+Ab^2+Bb+R-qC^2.
\]
Its values lie in $\{0,q\}$, since $-q$ would give a simple
root. Every rational root of $P$ is multiple, so the number
$k_v$ of distinct roots is $0,1$ or $2$. Summing over $b$
gives $-1-A=-k_vq$. If there is just one root $a$, then
$P(a+t)=t^4+a t^3+d t^2$. Evaluation at $\pm1$ gives $a=0$.
If there are two roots, the cubic coefficient gives opposite
roots, so $P=(b^2-1)^2$ and $q=1$. Thus $A\ne0$ whenever
$q=-1$. At every retained $v$ we have
\begin{align}
 k_v&=q(A+1)\pmod3,\qquad
 R=qC^2+q[\,k_v\ne1\,], \label{four:eq1}\\
 dR+[\,k_v=2\,]dA+C^2\,dq+qC\,dC&=0
                    \quad\text{if }k_v>0. \label{four:eq2}
\end{align}
Here brackets are indicators. The last equation uses the
$v$-derivative of $f$ at fixed $s=qC$ and $b=0$ when $k_v=1$,
or the average for $b=\pm1$ when $k_v=2$.

For clarity we give the entire finite elimination procedure.
All matrix operations are in the field of three elements.
Take the projective representatives with first nonzero
coordinate $1$ and $q\ne0$. There are 30, of which 15 have
$q=-1$. Loop through the $3^{10}$ coefficient vectors of
$A$ on unordered pairs of the four coordinates with repetition,
discarding those with $A=0$ at any of the latter 15 points.
For each surviving $A$, form the row of \eqref{four:eq1}
for $R$ and, when required, the four rows of \eqref{four:eq2}.
Use 35 columns for the monomials of $R$, one for the constant
and 21 for the products $c_i c_j$ with $i\le j$, where $c_i$
are the coefficients in \eqref{four:forms}. Derivatives are
taken before evaluation. Add both ordered cross terms in every
column with $i\ne j$. Eliminate the first 35 columns by row
operations. In the remaining rows substitute all $3^6$ vectors
$c$, including zero, for the product columns. The results are
\[
\begin{array}{c|c|r}
 \text{rank on the }R\text{ columns} &\#\text{ admissible }c&
       \#\text{ forms }A\\ \hline
 35&0&200\\
 35&1&2
\end{array}
\]
The last two $A$ are $q,-q$, each with $c=0$ only. This
contradicts the required nonzero $C$. The conditions used are
necessary, so imposing no further conditions at $q=0$ cannot
invalidate the exclusion. This proves the proposition.
\end{proof}
\section{Radicals of tangent forms of rank three or split rank two}
\label{sr:section}

Let $k=\mathbf F_3$, let $f$ be a quartic form on $V$, and write
$Z=\{x\in V:f(x)=0\}$. Throughout this section every point of $Z$
is singular. For $e\in Z$ write
\[
 f(se+w)=s^2q_e(w)+s g_e(w)+f(w),\qquad
 R_e=\operatorname{rad}q_e.
\]
We first locate a linear subspace of zeros, keeping track of its
position relative to the specified tangent form.

\begin{theorem}\label{sr:main}
Suppose $e\in Z$ satisfies either of the following conditions.
\begin{enumerate}
\item $\operatorname{rank}q_e=3$.
\item $q_e$ has split rank two and $\operatorname{rank}q_z\le 2$
for every $z\in Z$.
\end{enumerate}
Then $W=R_e\cap Z$ is a linear subspace of codimension at most four
in $V$.
\end{theorem}

\subsection{Restrictions to affine planes}

We use the uniqueness of the polynomial representing a function on
$k^m$ with degree at most two in each variable. This follows by
successive univariate interpolation. In particular, a homogeneous
cubic vanishing on $k^m$ is zero as a polynomial, since evaluation
on the coordinate axes first eliminates all pure cubes.

For $e,z\in Z$, singularity at both ends gives
\[
 f(se+tz)=s^2t^2q_e(z).
\]
If $q_e(z)=0$, every component of $\nabla f(se+tz)$ vanishes on
$k^2$ and hence identically. Its $s^2t$ coefficient is the corresponding
component of $\nabla q_e(z)$. Thus $z\in R_e$. In particular $e\in R_e$.
For any $w$ with $q_e(w)=0$ we have $g_e(w)=0$, since otherwise
$f(se+w)$ has a simple root in $s$. Consequently $f$ is constant
along the translates of $ke$ in $R_e$, and if $q_e(w)=0$ but
$w\notin R_e$, then $f(se+w)$ never vanishes.

For fixed $q_e(w)=\sigma\in\{1,-1\}$, completion of the square gives
\[
 f(se+w)=\sigma\bigl(s+g_e(w)/(2\sigma)\bigr)^2
                      + f(w)-\sigma g_e(w)^2 .
\]
On any affine plane of such $w$, with coordinates $(t,u)$, the
remainder $P=f(w)-\sigma g_e(w)^2$ therefore satisfies
\begin{equation}\label{sr:condition}
 P(k^2)\subseteq\{0,\sigma\},\qquad
 P(t,u)=0\ \Longrightarrow\ \nabla P(t,u)=0.
\end{equation}
Indeed, a value $-\sigma$ would give a simple root in $s$, and at a
zero of the remainder we may evaluate at the vertex of the square.

Suppose $P$ has degree at most four. Let $H$ denote its homogeneous
part of degree four, $a=[t^2u^2]H$, and $m$ the number of zeros of $P$.
Summing over the plane, only the monomial $t^2u^2$ contributes, so
\begin{equation}\label{sr:count}
 -\sigma m=\sum_{(t,u)\in k^2}P(t,u)=a
           =-\sum_{d\in\mathbf P^1(k)}H(d)\quad\text{in }k.
\end{equation}
The last equality follows by summing $H$ in pairs of opposite vectors.
On the line joining two distinct zeros in direction $d$, the
restriction has two double roots. If $H(d)=0$, the restriction
vanishes identically. Otherwise its value at the third point is
$H(d)$, so $H(d)=\sigma$.

\begin{lemma}\label{sr:cross}
If $P$ satisfies \eqref{sr:condition}, has leading form $t^2u^2$,
and has no cubic terms, then
\[
 P=(tu+c)^2\quad(c\in k)\quad\text{if }\sigma=1,\qquad
 P=t^2u^2-t^2-u^2\quad\text{if }\sigma=-1.
\]
\end{lemma}
\begin{proof}
For $\sigma=1$, \eqref{sr:count} gives $m=2,5$ or $8$. If $m\ge5$,
some horizontal line contains two zeros and hence consists of zeros.
Two such parallel lines would force every vertical line to consist
of zeros, contrary to \eqref{sr:count}. Each remaining horizontal
line thus has at most one zero. Any zero off the first line gives a
vertical line of zeros, so the zero set is exactly the union of one
horizontal and one vertical line. Translating their intersection to
the origin gives the polynomial $t^2u^2$ by uniqueness of the
representation of degree at most two in each variable.

If $m=2$, the line joining the zeros is neither horizontal nor vertical.
Translating the midpoint to the origin gives zeros $\pm(1,\delta)$
with $\delta=\pm1$, hence the polynomial $(tu-\delta)^2$ by the
same uniqueness. For $\sigma=-1$ any pair of zeros would lie on a
horizontal or vertical line of zeros, with no other zero possible
off that line. This contradicts $m\equiv1\pmod3$, so there is just
one zero. Moving it to the origin gives $t^2u^2-t^2-u^2$.
In all cases the original and translated polynomials have no cubic
terms. The coefficients of $t^2u$ and $tu^2$ then force the translation
to be zero.
\end{proof}

\begin{lemma}\label{sr:anisotropic}
Suppose $H$ is anisotropic and occurs as the degree-four part of
polynomials satisfying \eqref{sr:condition} for both signs of
$\sigma$. Then exactly one of the following holds.
\begin{enumerate}
\item $a=0$. Each sign occurs twice on $\mathbf P^1(k)$ and every
such $P$ is constant as a function. Its homogeneous quadratic part
is $-H_0$, where $H_0$ is the anisotropic quadratic form obtained
from $H$ by reducing $t^3=t$ and $u^3=u$.
\item $a\ne0$. The sign $a$ occurs three times and $-a$ once.
There are common linear coordinates on the plane in which
\[
 H=a(t^4+t^2u^2-u^4).
\]
For $\sigma=a$ there are two zeros. For $\sigma=-a$ there is one.
After moving their midpoint or the single zero to the origin,
respectively, the cubic part vanishes and the quadratic part is
$a(t^2+u^2)$ or $at^2$, respectively.
\end{enumerate}
\end{lemma}
\begin{proof}
No three zeros are collinear, by the observation after \eqref{sr:count}.
Each direction accounts for at most $\lfloor m/2\rfloor$ pairs, so
$\binom m2\le4\lfloor m/2\rfloor$ and $m\le4$. If $a=0$, the signs
split evenly by \eqref{sr:count}, and $m=0$ or $3$. Three zeros would
give three distinct directions of the same sign, so $m=0$.
The reduction of $H$ is quadratic since $a=0$, and it has the same
values as $H$. Comparing quadratic terms after reduction of the
constant function $P$ proves the first assertion.

If $a\ne0$, a polynomial with $\sigma=a$ has exactly two zeros by
\eqref{sr:count}. Their direction takes the value $a$, so the
direction sum in \eqref{sr:count} gives three occurrences of $a$
and one of $-a$. For $\sigma=-a$ we have $m=1$ or $4$, and a single
available direction rules out $4$.

Choose the horizontal direction along the two zeros of one polynomial
with $\sigma=a$ and the vertical direction along the unique direction
of value $-a$. Evaluating at the four directions gives
\[
 H=a(t^4+t^2u^2-u^4)+b_0(t^3u-tu^3).
\]
After centering the two zeros, the value function is
$a(1-t^2+t^2u^2)$. Its odd part vanishes as a function, so the odd
part of the polynomial has the form $c(t^3-t)+d(u^3-u)$.
Adding the gradients at the opposite zeros gives $c=d=0$.
Reduction of the even part now gives the actual quadratic part
$a(t^2+u^2)$. Taking the $u$ derivative at $(1,0)$ gives $b_0=0$.
If a second polynomial has its two zeros in direction $(1,j)$, repeat
this argument after the substitution $u\mapsto u+jt$. The coefficient
of $t^3u$ becomes $aj$, so $j=0$. This proves that the coordinates
work for every two-zero polynomial.

For $\sigma=-a$, centering the single zero gives the value function
$-a(t^2+u^2-t^2u^2)$. The gradient at the origin again eliminates
the odd part, and comparison after reduction gives the quadratic
part $at^2$ in the same coordinates.
\end{proof}

\subsection{The two tangent forms}

Write $V=ke\oplus U\oplus B$ with $R_e=ke\oplus B$ and put
$q=q_e|_U$. Use coordinates $s,v,b$ in these summands, so
\begin{equation}\label{sr:normal}
 f=s^2q(v)+s g(v,b)+h(v,b).
\end{equation}
We will repeatedly consider a pair $z,y\in W$ with $q_z(y)\ne0$.
Such a pair is independent modulo $ke$, since $f$ is constant in
the $e$ direction on $R_e$. We may take $z,y$ in $B$ and restrict
$b$ to $tz+uy$. Multiplying $f$ by a nonzero scalar, we obtain
$h(0,t,u)=t^2u^2$. The terms of $h$ cubic in $(t,u)$ involve only
$t^2u$ and $tu^2$, since $z,y$ are singular. Translating $t,u$ by
linear forms in $v$ eliminates these two terms, as is seen by
expanding $t^2u^2$. These changes preserve the $e$ direction and
the restriction to $R_e$. All tangent ranks can only decrease
under linear restriction.

\begin{proof}[Proof of Theorem~\ref{sr:main} in split rank two]
Choose coordinates $v=(v_1,v_2)$ with $q(v)=v_1v_2$. The cubic
$g$ vanishes whenever either coordinate is zero. By homogeneous
cubic interpolation on the two hyperplanes, $g$ is divisible
by $v_1v_2$ as a polynomial. A linear change of $s$ completes
the square, so we may take $g=0$. For fixed $q(v)=\sigma\ne0$,
the restriction of $h(v,b)$ to any affine plane in $B$ satisfies
\eqref{sr:condition}.

Suppose $z,y\in W$ have $q_z(y)\ne0$. Use the preceding normalization,
rescaling one of $v_1,v_2$ to retain $q(v)=v_1v_2$ if necessary.
Let $C(v)$ be the coefficient of $t^2u^0$ in $h$.
Lemma~\ref{sr:cross} gives
\[
 C(1,1)=0,\qquad C(1,-1)=-1.
\]
At the $t$ coordinate vector the restricted tangent form is
$u^2+C(v)$ in the increment variables. Its rank bound gives
$\operatorname{rank}C\le1$, hence $C=-(v_1-v_2)^2$ by the two values.
But the point $s=t=1$, $u=v_1=v_2=0$ is also a zero. Its restricted
tangent form is
\[
 u^2+v_1v_2-(v_1-v_2)^2
   =u^2+(v_1+v_2)^2+(v_1-v_2)^2,
\]
of rank three. This contradiction shows that any two points of
$W$ span a space of zeros. Hence $W$ is linear.

If $\operatorname{codim}_{R_e}W\ge3$, choose a three-dimensional
$D\subseteq B$ with $D\cap W=0$. Colour each point of $\mathbf P(D)$
by the value of $f$ there, which is $1$ or $-1$. A projective line
corresponds to a two-dimensional direction space $D_0\subset D$.
On every affine plane in $D$ parallel to $D_0$, both polynomials
$h((1,\sigma),b)$, $\sigma=\pm1$, have degree-four part $f|_{D_0}$.
Lemma~\ref{sr:anisotropic} shows that every projective line has
colour counts $2,2$ or $3,1$ in some order. If one line has counts
$2,2$, the polynomial $h((1,1),b)$ has no zero on any parallel
plane, hence none in $D$. This excludes any line with counts $3,1$.
Thus the counts have the same type on every line.

There are $13$ points and $13$ lines, and each pair of points belongs
to exactly one line. If $j$ points have colour $1$, counting pairs
of opposite colours gives $j(13-j)=13\cdot4$ or $13\cdot3$.
Either equality implies $13\mid j$, which is impossible for a
nonzero product with $0\le j\le13$. Hence
$\operatorname{codim}_{R_e}W\le2$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sr:main} in rank three]
Diagonalizing $q$ gives coordinates in which
\[
 q(v)=\varepsilon(v_1^2+v_2^2+v_3^2),\qquad \varepsilon=\pm1.
\]
Indeed, a pair of equal signs can be reversed using $(1,1),(1,-1)$
as a basis on the corresponding plane. We first describe
\eqref{sr:normal} with $b=(t,u)$ on any two-dimensional subspace
of $B$. The cubic $g$ vanishes for $v=0$ and for every $v$ with all
three coordinates nonzero. The first vanishing eliminates its pure
cubic part in $b$. At the other indicated vectors $v$, interpolation
in $b$ now makes each coefficient vanish. Since these vectors span
$U$, the terms quadratic in $b$ vanish. The coefficients of $t,u$
are quadratic forms in $v$ vanishing at every $(\pm1,\pm1,\pm1)$.
Summing over the signs, first without weights and then with weights
$v_i v_j$ for $i\ne j$, shows that these forms are diagonal of trace
zero. They are therefore linear combinations of $q$ and
$T(v)=v_2^2-v_3^2$. Translating $s$ by a linear form in $b$ gives
\begin{equation}\label{sr:g}
 g(v,b)=r(v)+T(v)\ell(b)
\end{equation}
with $\ell$ linear. This translation does not change the cubic
part of $h$ in $b$, since $g$ was already at most linear in $b$.

For $q(v)\ne0$, the polynomial
$P_v(b)=h(v,b)-q(v)g(v,b)^2$ satisfies \eqref{sr:condition}
with $\sigma=q(v)$. Its degree-four part is $H(b)=h(0,b)$, its
cubic part depends linearly on $v$, and its quadratic part is
\begin{equation}\label{sr:quadratic}
 C(v;b)-q(v)T(v)^2\ell(b)^2,
\end{equation}
where $C$ is homogeneous of degree two in each of $v,b$.

\smallskip
\noindent\emph{Linearity of $W$.}
Suppose $z,y\in W$ have $q_z(y)\ne0$. Normalize the plane they
span as above, eliminating the cubic part in $b$ before applying
\eqref{sr:g}. We have $H=t^2u^2$, and we write
\[
 T\ell=Gt+Ju,\qquad G=\lambda T,\qquad J=\mu T,\qquad
 C=C_1(v)t^2+B_1(v)tu+C_2(v)u^2.
\]
Put $d(1)=0$, $d(-1)=-1$. By Lemma~\ref{sr:cross} and
\eqref{sr:quadratic},
\[
 C_1(v)=d(q(v))+q(v)G(v)^2\qquad(q(v)\ne0).
\]
Write $(\lambda_1,\lambda_2,\lambda_3)=(0,\lambda,-\lambda)$
and define the $\mu_i$ similarly. At the coordinate vectors $e_i$
of $U$ we get $C_1(e_i)=d(\varepsilon)+\varepsilon\lambda_i^2$.
At $e_i\pm e_j$ with $i,j,l$ distinct the right hand side is
$d(-\varepsilon)-\varepsilon\lambda_l^2$ for both choices of sign.
Thus $C_1$ is diagonal and
\[
 2d(\varepsilon)+\varepsilon\sum_i\lambda_i^2=d(-\varepsilon).
\]
For $\varepsilon=-1$ this would require $\sum_i\lambda_i^2=1$,
whereas the sum is $0$ or $-1$. Hence $\varepsilon=1$ and
$\lambda\ne0$. Applying the same argument to $C_2$ gives $\mu\ne0$,
and we have $C_1=C_2=v_2^2+v_3^2$.

For $v=e_i\pm e_j$ we have $q(v)=-1$, so the mixed coefficient
of $P_v$ is zero. It follows that
$B_1(v)=G(v)J(v)=\lambda_l\mu_l$ for either sign.
Thus $B_1$ is diagonal with
$2\operatorname{tr}B_1=\sum_i\lambda_i\mu_i\ne0$.
Now choose $v$ with all three coordinates nonzero. Then $q(v)=0$
but $v\notin R_e$, so the polynomial
\[
 h(v,t,u)=t^2u^2-t^2-u^2+B_1(v)tu+c_1t+c_2u+c_0
\]
has no zero. At $t=\pm1$ its linear coefficients in $u$ must both
vanish. This forces $B_1(v)=0$, contradicting
$B_1(v)=\operatorname{tr}B_1\ne0$. Hence every two points of $W$
span a space of zeros, and $W$ is linear.

\smallskip
\noindent\emph{Codimension in the radical.}
Suppose $\operatorname{codim}_{R_e}W\ge2$. Choose a plane in $B$
meeting $W$ only at zero, so $H$ is anisotropic. Here we can scale
$f$ to take $\varepsilon=1$. Since $q$ represents both signs,
Lemma~\ref{sr:anisotropic} applies to the family $P_v$.

If $a=[t^2u^2]H=0$, the quadratic parts of all $P_v$ equal $-H_0$.
If $a\ne0$, use the common coordinates from the lemma.
The translations centering the polynomials depend linearly on $v$.
Indeed, translating $(t,u)$ by $(c,d)$ adds $2ac,2ad$ to the
coefficients of $tu^2,t^2u$, respectively. These coefficients
are linear in $v$ before the translation and zero afterwards.
We can thus center all the polynomials at once by a linear change
of coordinates in $(v,b)$. Formula \eqref{sr:quadratic} retains
its form, since the coefficient of $b$ in $g$ is unchanged and
the new $h$ is still homogeneous of degree four.

In either case denote the resulting quadratic parts by $A_+,A_-$
according to $q(v)=1,-1$. Comparing \eqref{sr:quadratic} at
$e_i+e_j$ and $e_i-e_j$ shows that $C$ is diagonal in $v$.
As $T(e_i)+T(e_j)=-T(e_l)$ for $i,j,l$ distinct, evaluation at
the axes and their pairwise sums gives
\[
 A_-=2A_++\sum_i T(e_i)^2\ell^2,\qquad A_-+A_+=-\ell^2.
\]
But the left side of the second equality is $-2H_0$ if $a=0$,
and $a(-t^2+u^2)$ otherwise. Both have rank two, whereas the
right side has rank at most one. This proves
$\operatorname{codim}_{R_e}W\le1$ and completes the proof.
\end{proof}

\begin{corollary}\label{sr:modnine}
Under either hypothesis of Theorem~\ref{sr:main}, if
$\dim V\ge9$, every homogeneous quartic lift $F$ of $f$ over $\mathbf Z_3$
has a primitive zero modulo $9$.
\end{corollary}
\begin{proof}
Lift a basis of $W$ to the columns of a matrix $L$ over $\mathbf Z_3$.
All partial derivatives of $f|_W$ vanish as functions, and hence
as homogeneous cubics. Euler's identity gives $f|_W=0$ as a
polynomial, so $G(Y)=F(LY)/3$ is integral. There are at least
five variables. Summing $1-\overline G^2$ over their residue classes
gives zero in $k$, since total degree eight does not suffice to
give every variable a positive even exponent. The origin contributes
one, so $\overline G$ has a nonzero zero. Lifting it and applying
$L$ gives the assertion.
\end{proof}

\begin{remark}\label{sr:examples}
Both hypotheses occur. For rank three take
\[
 f=s^2\sum_{i=1}^3v_i^2+\sum_{i=1}^3v_i^4+v_1^2v_2v_3.
\]
With one or two nonzero $v_i$ its value is
$(s^2+1)\sum_i v_i^2\ne0$, and with three it is $v_1^2v_2v_3\ne0$.
For split rank two take
\[
 f=s^2v_1v_2+v_1^4+v_2^4+v_1^2v_2^2+v_1^3v_2.
\]
It takes value $1$ when just one $v_i$ is nonzero and
$(s^2+1)v_1v_2$ when both are nonzero. In both examples the zeros
are precisely $v=0$ and are singular. Their tangent forms are the
indicated quadratic forms multiplied by $s^2$. One may adjoin any
number of unused variables.
\end{remark}
\section{A rank-one point in a possibly mixed family}\label{one:section}

Here and below, a \emph{norm} over $k=\mathbb F_3$ is a polynomial
$N(A,B)=A^2+B^2$ with $A,B$ quadratic forms. Multiplication
by $-1$ does not change this class, since
$-N(A,B)=N(A+B,A-B)$.

\begin{proposition}\label{one:theorem}
Suppose every rational zero of a quartic form $f$ over $k$ is
singular and every tangent quadratic form at such a zero has
rank at most two, with anisotropic nondegenerate quotient.
If there is a tangent form of rank one, then $f$ is a norm
or vanishes identically on a linear subspace of codimension
at most four.
\end{proposition}

\begin{proof}
Rescale and choose coordinates $(s,y,w)$ so that the rank-one
point is the $s$-axis and its tangent form is $y^2$.
The coefficient of $s$ must vanish for $y=0$, since otherwise
a univariate linear equation gives a nonsingular zero. This
coefficient is a cubic, so it is divisible by $y$ as a
polynomial. Completing the square gives
\[
 f=(sy+A(y,w))^2+K(y,w).
\]
Set $P(w)=K(1,w)$. Its values lie in $\{0,1\}$, since
$P(w)=-1$ gives a simple zero in $s$. At a zero of $P$,
the polynomial change of coordinate $s'=s+A(1,w)$ is invertible
with invertible differential. At the corresponding singular
zero, the quadratic term in this chart is therefore equivalent
to $(ds')^2$ plus the quadratic term of $P$. It follows that
$P$ has no linear term at the zero and its quadratic term is
a square, possibly zero. Indeed a second coefficient $-1$
would give a split plane.

If $P$ has a zero, translate $w$ in the chart (homogeneously
this adds a vector times $y$) and apply Lemma~\ref{af:slice}.
The square alternative homogenizes to a square. In the other
case we have
\[
 K=y^2L^2+T^4-L^2T^2+b(L^3T-LT^3).
\]
Complete $L,T$ to coordinates $L,T,v$ on the $w$-space.
On the chart $y=0,L=1,T=t$ with $t=\pm1$, $K$ vanishes
and its derivative in $T$ is $-t+b$. Choose $t$ for which
this is nonzero. Thus $A(0,1,t,v)$ has no zero, since
otherwise $f$ has a nonsingular zero there. An affine quadratic
polynomial over $k$ whose quadratic part has rank at least
two has a zero. Indeed a nonzero linear term on the radical
suffices, and after completing squares a nondegenerate binary
form represents every field element. Consequently the
quadratic restriction $A(0,0,0,v)$ has rank at most one.
Setting $y=L=T=0$ and killing this last form by at most one
linear condition gives the required subspace.

It remains to handle $P$ constantly $1$ on rational points.
Let $B(w)=A(0,w)$ and $D(w)$ be the quadratic form giving the
values of $K(0,w)$ as in Lemma~\ref{af:missing}. If
$D(w)=-1$ and $B(w)\ne0$, all $(s,0,w)$ are zeros but their
$y$-derivatives vary with $s$ with nonzero slope $2B(w)$.
Thus $B$ vanishes on $D=-1$. For the second alternative of
Lemma~\ref{af:missing}, impose $y=0$ and $w\in\operatorname{rad}D$.
The resulting restriction of $f$ vanishes as a polynomial,
by singularity and \eqref{af:alternating}. In the third
alternative $B=0$. The gradient of $K(0,w)$ is a linear
function of $w$ on rational points, since the quartic is a
sum of terms $w_i^3w_j$. It vanishes at the zeros of $D$,
which span the space since $\operatorname{rank}D\ge4$.
This forces the quartic to be zero, contradicting the rank
of $D$.

In the first alternative $D=L^2$ for a possibly zero linear
form $L$. Set $U=\ker L$. If the zeros of $B|_U$ do not
span $U$, its nondegenerate quotient is anisotropic and has
dimension at most two. The conditions $y=L=0$ and the
radical of $B|_U$ then suffice. Assume those zeros span $U$.
Write $K=y^4+y^3C_1+y^2C_2+yC_3+C_4$ with the subscripts
denoting degrees in $w$. Comparing $P(w)$ and $P(-w)$, and
using homogeneous interpolation in degrees two and three,
gives $C_2=-L^2$ and $C_3=-C_1^3$. At every zero of $B|_U$
the $y$- and $w$-derivatives give $C_1=0$ and $dC_4=0$.
It follows that $C_1$ is a multiple of $L$, and that the
alternating matrix of $C_4-L^4$ kills $U$, hence vanishes.
Thus $K$ depends only on $y,L$. If $L=0$ it is $y^4$,
and otherwise it takes value $1$ on every nonzero pair
$(y,L)$ and is a square by Lemma~\ref{af:positive}.
This proves the proposition.
\end{proof}
\section{A line with transverse radicals}\label{tr:section}

Throughout this section \(k=\mathbf F_3\), \(V=k^n\), and \(f\) is a
homogeneous quartic over \(k\). We assume that every \(k\)-rational zero
of \(f\) is singular. For a zero \(e\), write \(q_e(v)\) for the
coefficient of \(s^2\) in \(f(se+v)\), and \(R_e\) for its radical.
The polar form of \(q_e\) has matrix equal to the Hessian of \(f\) at
\(e\). We use
\[
 N(x)=x_1^2+x_2^2=x\cdot x,\qquad Jx=(-x_2,x_1)^T .
\]

\begin{theorem}\label{tr:theorem}
Suppose \(e,h\) are independent and their span consists of zeros of
\(f\). Suppose also that \(q_e,q_h\) have rank two, that both are
anisotropic on the quotients by their radicals, and that
\(\operatorname{codim}_V(R_e\cap R_h)=4\).
Then there are homogeneous quadratics \(G_1,G_2\) over \(k\) such that
\(f=G_1^2+G_2^2\) as polynomials.
\end{theorem}

The form \(N(sx+ty)\), where \(x,y\) are independent columns of two
variables each, satisfies these hypotheses on the line with coordinates
\(s,t\). In fact \(sx+ty=0\) at every rational zero, and the two
coordinate points have tangent quadratics \(N(x),N(y)\).

We will use the fact that a homogeneous cubic over \(k\) is determined by
its values. Indeed, reduction by \(X_i^3=X_i\) affects only the pure
cubes, which become distinct linear terms. Polynomials of degree at most
two in each variable are determined by their values by successive
univariate interpolation.

\subsection{A normal form along the line}

Choose coordinates \(se+th+v\) with \(v\) in a complement of the span
of \(e,h\). The restrictions of all partial derivatives to this span
are zero cubics, by the interpolation observation. Thus terms of total
degree at least three in \(s,t\) vanish. For the terms of degree four
this also follows from Euler's identity. Hence
\[
 f=s^2 q_e(v)+2st M(v)+t^2 q_h(v)+2sA(v)+2tB(v)+U(v).
\]
We can put \(q_e=N(x)\), \(q_h=N(y)\) using independent pairs of
coordinates. Indeed, a diagonal anisotropic binary form has coefficients
of the same sign, and \(N(a+b,a-b)=-N(a,b)\). The codimension assumption
makes the four linear coordinates independent. Write \(v=(x,y,w)\).

For fixed \(v\), a nonsingular split quadratic part in \(s,t\) would
give a simple zero. After a translation and an invertible linear change,
the polynomial would have the form \(ab+c\) up to a nonzero factor.
Consequently
\[
 N(x)N(y)-M(v)^2\ne -1,
\]
since a binary symmetric matrix of determinant \(-1\) over \(k\) is split.
In particular \(M=0\) if either column vanishes. Quadratic interpolation
shows that \(M\) is bilinear in \(x,y\). Write \(M=x'\cdot y\), with
\(x'\) linear in \(x\). If \(x\ne0\), taking \(N(y)=-N(x)\) forces
\(M\ne0\), so \(x'\ne0\). Taking \(y=Jx'\) gives \(M=0\), whence
\(N(x')=N(y)=N(x)\). We may therefore use \(x'\) as the first column,
calling it \(x\) again. Put
\[
 X=[x\ y],\qquad S=(s,t)^T,\qquad D=\det X.
\]
We now have \(f=N(XS)+2sA+2tB+U\).

The linear part in \(S\) must vanish on \(\ker X\), since otherwise
restriction to that direction would yield a simple zero. Thus
\[
 A(0,y,w)=B(x,0,w)=0,\qquad B(x,\pm x,w)=\pm A(x,\pm x,w).
\]
These are polynomial identities by homogeneous cubic interpolation.
For a column \(z\) of two variables, the polynomial
\[
 b A(az,bz,w)-a B(az,bz,w)
\]
is divisible by \(ab(a-b)(a+b)\). Its degree in \(a,b\) is at most
four, so it equals \((a^3b-ab^3)K(z)\) for a binary cubic \(K\).
The terms of degree four in \(a,b\) have no dependence on \(w\).

Subtract \(K(x)\) and \(K(y)\) from \(A\) and \(B\), respectively,
and denote the results by \(A',B'\). We have the polynomial identity
\[
 b A'(az,bz,w)-a B'(az,bz,w)=0 .
\]
It follows that \(D\) divides \(y_i A'-x_i B'\) for \(i=1,2\).
Indeed, invert \(x_1\) and substitute \(z=x,\ a=1,\ b=y_1/x_1\).
Both expressions vanish at \(y_2=x_2y_1/x_1\). The polynomial
\(D=x_1y_2-x_2y_1\) is primitive and linear in \(y_2\), and is
coprime to \(x_1\), so the divisibility holds in the original ring.
The inverse matrix formula gives \((A',B')^T=X^T P\) for a column
\(P\) of homogeneous quadratics. On completing the square we obtain
\begin{equation}\label{tr:form}
 f=N(XS+P)+2S^T k_X+V_4,\qquad
 k_X=(K(x),K(y))^T,\qquad V_4=U-N(P).
\end{equation}

\subsection{First derivatives on invertible matrices}

To prove that \(K=0\), first restrict to \(w=0\), retaining the symbols
\(P,V_4\) for the restrictions. We differentiate rational functions in
the localization at \(D\) before evaluating at rational points. Put
\(R=X^{-T}k_X\). For invertible \(X\), we have
\[
 f=N(XS+P+R)+V_4-2P\cdot R-N(R).
\]
If the last three terms had nonzero sum, the fact that \(N\) represents
both nonzero elements of \(k\) would give a simple zero in \(S\).
Hence their sum vanishes at every invertible \(X\). Taking
\(S=-X^{-1}(P+R)\) gives a zero of \(f\). Singularity at this zero
implies
\begin{equation}\label{tr:jet}
 \mathrm d\big(V_4-2P\cdot R-N(R)\big)=0
 \qquad (X\in\mathrm{GL}_2(k)).
\end{equation}
For a fixed \(K\), this is an affine linear condition on \(P,V_4\).
We use auxiliary solutions of this condition only to eliminate \(K\).

Changing the signs of the two columns independently and interchanging
them gives a group of order eight preserving \(R\). Averaging \(P,V_4\)
over this group gives another solution of \eqref{tr:jet}, now of the form
\[
 P=P_0(x)+P_0(y),\qquad
 V_4=V_0(x)+V_0(y)+V_{22}(x,y),
\]
where \(V_{22}\) has bidegree \((2,2)\). Write
\[
 K(x)=a x_1^3+b x_1^2x_2+c x_1x_2^2+d x_2^3,\qquad
 \ell(x)=b x_1-c x_2 .
\]
Then \(\nabla K(x)=\ell(x)Jx\) and
\(K(x+y)=K(x)+K(y)+D(\ell(x)-\ell(y))\). For
\[
 H=\begin{pmatrix}1&1\\1&-1\end{pmatrix},\qquad
 L=\ell(x)Jx+\ell(y)Jy,
\]
expansion gives
\[
 H^{-T} k_{XH}=k_X+(-D\ell(y),D\ell(x))^T=k_X+X^T L,\qquad
 R(XH)=R(X)+L.
\]
Substitution in \eqref{tr:jet} therefore gives another solution
\[
 P'=P(XH)+L,\qquad V_4'=V_4(XH)-2P(XH)\cdot L-N(L).
\]
Now \(P(XH)=2P(X)=-P(X)\) by the quadratic identity for \(P_0\).
Average the new and old solutions, then average again over the eight
signed permutations. We retain the displayed decomposition of \(V_4\)
and obtain
\begin{equation}\label{tr:averaged}
 P_0(x)=-\ell(x)Jx.
\end{equation}

\subsection{Compatibility in four directions}

Let \(E_x,E_y\) be the Euler derivations in the two columns separately.
Write
\[
 R=R_x+R_y,\qquad R_x=-Jy\,K(x)/D,\qquad R_y=Jx\,K(y)/D .
\]
The bidegrees of the two terms are \((2,0),(0,2)\), respectively.
Apply \(E_x-E_y\) in \eqref{tr:jet}. The terms of bidegree \((2,2)\)
drop out, and \(4=1\) in \(k\). We obtain
\[
 V_0(x)-V_0(y)=M_0(x,y)-M_0(y,x),\qquad
 M_0(x,y)=N(R_x)+2P_0(x)\cdot R_x.
\]
By \eqref{tr:averaged} and \(D^2=1\) at the invertible rational matrices,
\[
 M_0(x,y)=N(y)K(x)^2-(x\cdot y)\det[x\ y]\,\ell(x)K(x).
\]
Set \(T(x,y)=M_0(x,y)-M_0(y,x)\).
For any three pairwise independent vectors,
\[
 T(x,y)+T(y,z)+T(z,x)=0.
\]
Use the four directions
\(u=(1,0)^T,\ v=(0,1)^T,\ r=(1,1)^T,\ t=(1,-1)^T\).
Their \(K\)-values are \(a,d,a+b+c+d,a-b+c-d\), and their
\(\ell\)-values are \(b,-c,b-c,b+c\), in that order.
For the triples \((u,v,r)\) and \((u,r,t)\) the identity gives,
respectively,
\[
 -a^2+ac-b^2-bd+c^2+d^2=0,\qquad ad+bc=0.
\]
If \((a,b)\ne(0,0)\), the second relation gives
\((c,d)=\lambda(a,-b)\). The first then becomes
\[
 (\lambda^2+\lambda-1)(a^2+b^2)=0,
\]
which is impossible over \(k\). Thus \(a=b=0\), and \(c^2+d^2=0\)
forces \(c=d=0\). This proves \(K=0\).

\subsection{Restoring the additional variables}

Return to the original \(P,V_4\) in \eqref{tr:form}, with all \(w\)
restored. Since \(K=0\), the same completion of the square and
singularity argument gives
\[
 V_4(X,w)=0,\qquad \nabla_{X,w} V_4(X,w)=0
 \quad\text{for every invertible \(X\) and all \(w\).}
\]

\begin{lemma}\label{tr:cubic}
A homogeneous cubic in \(X,w\) vanishing for all invertible \(X\)
and all \(w\) is the zero polynomial.
\end{lemma}
\begin{proof}
First omit \(w\). For a cubic \(G(x,y)\), separate the even part in
\(y\) to obtain
\(G_{30}(x)+G_{12}(x,y)=0\) whenever \(D\ne0\), with subscripts
denoting bidegrees. For fixed \(x\ne0\), the binary quadratic
\[
 G_{12}(x,y)+G_{30}(x)\det[x\ y]^2
\]
vanishes in three distinct projective directions of \(y\), so it is
identically zero. Evaluate the resulting identity at \(x=u,v,r=u+v\).
Since \(G_{12}\) is linear in \(x\) and the three quadratics
\(\det[u\ y]^2,\det[v\ y]^2,\det[r\ y]^2\) are linearly independent,
all three values of \(G_{30}\) are zero. Hence \(G_{12}=0\), and
\(G_{30}\) vanishes everywhere, so it is the zero cubic. Interchanging
\(x,y\) handles the remaining bidegrees. Multiplication by a fixed
monomial to reach degree three proves the same assertion for homogeneous
polynomials of smaller degree.

With \(w\) restored, collect coefficients of monomials in \(w\).
At each fixed invertible \(X\), reduction by \(w_i^3=w_i\) can combine
only a pure cube with a linear term. The other coefficients vanish by
the preceding paragraph. Each combined coefficient is \(a+Q(X)\)
for a scalar \(a\) and a homogeneous quadratic \(Q\). Multiplying by
\(x_1\) and replacing \(a x_1\) by \(a x_1^3\) in the values gives
a homogeneous cubic vanishing on the invertible matrices. Thus
\(Q=-a x_1^2\) as a polynomial. Similarly \(Q=-a x_2^2\), so
\(a=0\) and \(Q=0\).
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{tr:theorem}]
The lemma applies to each partial derivative of \(V_4\). Euler's
identity in degree four gives \(V_4=0\), and \eqref{tr:form} now
reads \(f=N(XS+P)\).
\end{proof}

\begin{corollary}\label{tr:modnine}
If \(n\ge9\) under the hypotheses of Theorem~\ref{tr:theorem}, every
homogeneous lift \(F\) over \(\mathbf Z_3\) has a primitive zero
modulo \(9\).
\end{corollary}
\begin{proof}
Choose homogeneous lifts \(\widetilde G_i\) of the quadratics and
write \(F=\widetilde G_1^2+\widetilde G_2^2+3H\).
The polynomial
\((1-G_1^2)(1-G_2^2)(1-\overline H^{\,2})\)
has degree at most sixteen. Its sum over \(k^n\) is zero in \(k\),
since a monomial contributing to the sum must have a positive even
exponent in every variable. This sum counts the common zeros of
\(G_1,G_2,\overline H\) modulo three. The origin contributes one,
so a nonzero common zero exists. Any integral lift of this point gives
the required primitive zero.
\end{proof}
\section{A zero plane with a common radical of codimension three}
\label{three:section}

Let \(k=\mathbf F_3\), let \(V\) be a finite-dimensional \(k\)-space, and let
\(f\) be a quartic form on \(V\) all of whose \(k\)-rational zeros are
singular. At a zero \(e\), write \(q_e(v)\) for the coefficient of \(r^2\)
in \(f(re+v)\), and \(R_e\) for the radical of its polar form.
Write \(N(X)=X_1^2+X_2^2\) for a column \(X\) of length two.

\begin{proposition}\label{three:main}
Suppose that \(W=\langle e_1,e_2\rangle\) is a two-dimensional subspace
on which \(f\) vanishes. Suppose further that
\[
  q_e(v)=0\ \Longrightarrow\ v\in R_e\quad(e\in W),\qquad
  \operatorname{codim}_V(R_{e_1}\cap R_{e_2})=3 .
\]
Then at least one of the following holds.
\begin{enumerate}
\item \(f=c(Q_1^2+Q_2^2)\) for \(c\in k^\times\) and quadratic forms
      \(Q_1,Q_2\).
\item The restriction of \(f\) to some subspace of codimension three
      is the zero polynomial.
\end{enumerate}
\end{proposition}

\subsection{The quadratic part along the plane}

We use three elementary interpolation facts. A polynomial of individual
degrees at most two is determined by its values on the ternary grid, by
successive univariate interpolation. If a polynomial of total degree at most
four vanishes on that grid, division by the polynomials \(X_i^3-X_i\) gives
\[
             \sum_i (X_i^3-X_i)L_i(X),\qquad \deg L_i\le 1,
\]
since the reduced remainder vanishes. If its first derivatives vanish there
as well, the polynomial is zero, since the \(i\)-th derivative on the grid
is \(-L_i\). Finally a homogeneous cubic vanishing on the grid is zero,
as the \(L_i\) are then constants and the linear part vanishes.

Choose coordinates \(w=(s,t)^T\) on \(W\) and \(v\) on a complement. The
first derivatives of \(f\) restrict to cubics vanishing on \(W\), hence to
zero polynomials. This eliminates the terms of degree three in \(w\) and,
by Euler's identity, those of degree four. Thus
\begin{equation}\label{three:expand}
 f=s^2 A(v)+st B(v)+t^2 C(v)+2w^T D(v)+G(v)
\end{equation}
with \(A,B,C\) quadratic, \(D\) a column of two cubics and \(G\) quartic.
The first three terms give \(q_{se_1+te_2}(v)\). Each such quadratic form
has rank at most two. Indeed, among three nonzero diagonal coefficients
either two have opposite signs, or all three are equal. Either case gives
a nontrivial zero on a nondegenerate subspace.

For each fixed \(v\), the quadratic part in \(w\) cannot be nonsingular
and split. Otherwise a linear change followed by a translation would reduce
the polynomial in \(w\) to \(st\) plus a constant, with a simple zero at
\(s=1\). The discriminant criterion for two distinct rational factors
therefore gives
\begin{equation}\label{three:disc}
                      B(v)^2-A(v)C(v)\ne 1,
\end{equation}
where \(4=1\) in \(k\).

For a quadratic form, consider the subspace of the dual annihilating its
radical. The two such subspaces for \(A,C\) have sum of dimension three.
Interchanging the basis vectors if necessary, assume that \(A\) has rank
two. At a vector in the common radical of \(A,C\), equation
\eqref{three:disc} forces \(B(v)=0\). The hypothesis for \(e_1+e_2\)
then puts this vector in the radical of \(A+B+C\), thus also of \(B\).
Consequently all three forms depend on just three coordinates \(u=(x,y,z)\).
Denote the remaining complementary coordinates by \(h\).

After multiplying \(f\) by a nonzero constant we may write
\[
 A=x^2+y^2,\qquad C=a x^2+d z^2,\qquad d=\pm1,\quad a\in\{0,d\}.
\]
If \(C\) has rank two, take \(x\) to span the common line of the two
dual subspaces. Diagonalize each form retaining \(x\) as one coordinate.
Anisotropy on the nondegenerate quotient forces the two nonzero diagonal
entries in each form to agree. If \(C\) has rank one, use \(z\) alone
for \(C\).

The first finite check gives linear forms \(p,q\) such that
\begin{equation}\label{three:columns}
                     C=p^2+q^2,\qquad B=2(xp+yq).
\end{equation}
Here are the complete tests. For each pair \(d,a\), enumerate the \(3^6\)
ternary quadratic forms \(B\). Test \eqref{three:disc} on all thirteen
projective points, and for \(A+C+B\) and \(A+C-B\) require that the
gradient vanish at every projective zero. The counts are
\[
\begin{array}{c|rrrr}
 (d,a)&(1,0)&(1,1)&(-1,0)&(-1,-1)\\\hline
 \text{retained forms}&4&8&4&8 .
\end{array}
\]
Independently enumerate the \(3^6\) pairs \(p,q\) of ternary linear forms,
retain those giving \(C\) and check that the resulting expressions for
\(B\) include the entire retained list. Comparison on the thirteen points
is exact by quadratic interpolation.

Thus the quadratic part in \(w\) is \(N(Mw)\), where \(M\) has columns
\((x,y)^T,(p,q)^T\). Since \(z\) occurs in \(C\), the image of
\(u\mapsto M\) is a hyperplane in the space of two-by-two matrices.
Right multiplication by an invertible matrix corresponds to a change of
basis on \(W\). On the left we may use any similitude of \(N\), absorbing
its multiplier by rescaling \(f\). Write the hyperplane equation as
\(\operatorname{tr}(T^T M)=0\). If \(T\) is invertible, right
multiplication alone takes this equation to equality of the diagonal
entries. Otherwise it is of the form \(\ell^T M r=0\) for nonzero
\(\ell,r\). The similitudes of \(N\) act transitively on nonzero vectors,
since the matrix with columns \((i,j)^T,(-j,i)^T\) has multiplier
\(i^2+j^2\). The same holds on the dual by inverse transpose. We may
therefore make the bottom right entry zero in this case. Renaming the
coordinates gives
\begin{equation}\label{three:normal}
 M=\begin{pmatrix}x&z\\y&b x\end{pmatrix},\qquad b\in\{0,1\},\qquad
 f=N(Mw)+2w^T D(u,h)+G(u,h).
\end{equation}

At fixed \(u,h\), a nonzero linear term along \(\ker M\) would give a
simple zero. Hence \(D\in\operatorname{im} M^T\) pointwise. At \(u=0\)
this gives \(D(0,h)=0\) as a polynomial by cubic interpolation, so \(D\)
has degree at most two in \(h\). When \(M\) is invertible, the constant
remaining after completion of the square must vanish. In fact \(N\)
represents both nonzero scalars and has nonzero gradient away from the
origin. Thus the centre of the completed square is a zero and all first
derivatives of \(f\) vanish there.

\subsection{The case of a nonsingular determinant conic}

Suppose \(b=1\) and let \(\Delta=x^2-yz\). First restrict to any graph
\(h=H(u)\) with \(H\) linear. All zeros of the restriction remain singular.
In this subsection write \(D,G\) for the resulting ternary forms.
Parametrize the determinant conic by \(u=(UV,U^2,V^2)\), so that
\[
            M=\binom{V}{U}\begin{pmatrix}U&V\end{pmatrix}.
\]
The map on cubic pairs given by
\[
 D\longmapsto V D_1(UV,U^2,V^2)-U D_2(UV,U^2,V^2)
\]
is onto the space of binary septics. Every monomial of degree six is a
product of three of \(UV,U^2,V^2\). The kernel has dimension \(20-8=12\)
and consists exactly of \(M^TP\) for pairs \(P\) of ternary quadratic
forms. This subspace is in the kernel and has dimension twelve since
\(\det M\) is a nonzero polynomial.

The pointwise image condition implies that the septic vanishes at all four
rational projective points. It is divisible by the product \(UV(U^2-V^2)\)
of the corresponding distinct linear factors. Writing the quotient as
\(\alpha U^3+\beta U^2V+\gamma UV^2+\delta V^3\) yields
\[
 D=M^T P+E,\qquad E=(e,0)^T,\qquad
 e=(y-z)(\alpha y^2+\beta xy+\gamma yz+\delta xz).
\]
Indeed \(Ve\) gives the stated septic after substitution. Put
\(J=G-N(P)\), so that
\[
                  f=N(Mw+P)+2w^T E+J.
\]
At each of the nine projective representatives with \(\Delta\ne0\), set
\(p=M^{-T}E\) and \(r=M^{-1}(P+p)\). The centre is \(w=-r\), where
\(Mw+P=-p\). Taking derivatives first and substituting \(w=-r\) afterwards
gives
\begin{equation}\label{three:gradient}
             J_i=2\big(r^T E_i-p^T M_i r+p^T P_i\big).
\end{equation}
Subscripts here denote partial derivatives with respect to \(u_i\).
For fixed \(E\) the right side is affine linear in the twelve coefficients
of \(P\).

The second finite check rules out \(E\ne0\). Simultaneously scaling \(E,P\)
and scaling \(J\) by the square of the same factor preserves
\eqref{three:gradient}. Thus we use all forty coefficient vectors
\((\alpha,\beta,\gamma,\delta)\) whose first nonzero entry is one. For
each vector stack the twenty-seven equations \eqref{three:gradient}. Write
\(R(P)\) for the right side of this system. The first fifteen columns are
the gradients of the ternary quartic monomials, the next twelve columns are
\(R(0)-R(\epsilon_j)\) for the standard basis vectors in the coefficient
space of \(P\), and the augmented column is \(R(0)\). For every one of
the forty vectors, the coefficient rank is \(21\) and the augmented rank
is \(22\). Thus \(E=0\). The first fifteen columns have rank fifteen,
so in this case \(J=0\) as a polynomial.

For both enumerations use the representatives with first nonzero
coordinate one. Monomials are indexed by nondecreasing tuples of
coordinate indices. For each rank computation eliminate from the
left, using each nonzero pivot as its own inverse in \(k\).

\subsection{Passing from the graphs to the whole space}

Restore the variables \(h\), still with \(b=1\). On every graph above
each component of \(\operatorname{adj}(M^T)D\) is divisible by
\(\Delta\). Take \(h=\lambda x h_0\) for any fixed vector \(h_0\) and
\(\lambda=0,1,-1\). Since \(D\) has degree at most two in \(h\), three-point
interpolation isolates the coefficients of the powers of \(\lambda\).
Cancel the powers of \(x\), which is coprime to \(\Delta\), and interpolate
in the coordinates of \(h_0\). Both interpolations work over
\(k[x,y,z]/(\Delta)\) since their matrices are invertible over \(k\).
Thus \(\operatorname{adj}(M^T)D\) is divisible by \(\Delta\) coefficient
by coefficient. This gives a global quadratic pair \(P\) with \(D=M^T P\).

Set \(J=G-N(P)\). The uniqueness of \(P\) on each graph shows that \(J\)
restricts to the zero polynomial on every such graph. To pass to a global
identity, fix \(u\) with \(\Delta(u)\ne0\). The value and the derivatives
with respect to \(h\) at the centre show that \(J(u,h)\) and its first
derivatives in \(h\) vanish at every \(h\). Thus it is zero as a polynomial
in \(h\) by the interpolation argument at the beginning of this section.
Its degree-four terms in \(h\) are independent of \(u\), and those of
degree three have coefficients linear in \(u\). The admissible values of
\(u\) include \((1,0,0),(1,1,0),(1,0,1)\), so both parts vanish identically.
Now \(J\) has degree at most two in \(h\). Applying the same interpolation
with \(h=\lambda x h_0\) gives \(J=0\). This proves the first alternative
of Proposition~\ref{three:main} when \(b=1\).

\subsection{The case of a reducible determinant}

Let \(b=0\). The pointwise image condition gives \(D_2=0\) on \(z=0\).
Hence \(D_2=zP_1\) by homogeneous cubic interpolation. On \(y=0,z=1\)
the same condition gives \(D_1-xP_1=0\) pointwise. This polynomial in
\(x,h\) has degree at most three and has no pure cubic terms in \(h\).
It can therefore only be \(\lambda(x^3-x)\) for a scalar \(\lambda\).
Homogenizing and restoring \(y\) gives
\[
        D=M^TP+(\lambda T,0)^T,\qquad T=x(x^2-z^2).
\]
Writing \(P=(P_1,P_2)^T\) and \(J=G-N(P)\), we obtain
\begin{equation}\label{three:reducible}
 f=(xs+zt+P_1)^2+(ys+P_2)^2+2\lambda sT+J .
\end{equation}

Suppose first that \(\lambda=0\). On \(z=1,y=\pm1\), the matrix is
invertible. At the centre, the value and the gradient give vanishing of
\(J\) and all its first derivatives. Interpolation makes the restriction
of \(J\) to each of these two slices the zero polynomial in \(x,h\).
Homogenization shows that \(y^2-z^2\) divides \(J\). Write
\(J=(y^2-z^2)L\). The derivative in \(y\) gives vanishing of \(L\) on
the same two slices. Interpolation and homogenization now give
\(J=\kappa(y^2-z^2)^2\).

If \(\kappa\ne0\), take \(y=1,z=0\) and choose \(x\) with
\(N((x,1)^T)=-\kappa\). Fix \(h\) and write
\(P=a(x,1)^T+d(-1,x)^T\). Equation~\eqref{three:reducible} becomes
\[
                  f=-\kappa\big((s+a)^2+d^2-1\big).
\]
If \(d=0\), the choice \(s+a=1\) gives a simple zero. If \(d\ne0\),
take \(s+a=0\), giving a zero for every \(t\). Yet the coefficient of
\(t\) in the derivative with respect to \(z\) is \(-2d\ne0\).
Both possibilities contradict singularity. Hence \(\kappa=0\) and the
first alternative holds.

Finally suppose \(\lambda\ne0\). On \(z=1,y=\epsilon=\pm1\), the
polynomial \(T\) vanishes pointwise and the centre has
\(s=-\epsilon P_2\). Since \(T_x=-1\) there, the value and derivatives give
\begin{equation}\label{three:slices}
        J=0,\qquad J_{h_i}=0,\qquad J_x=-2\lambda\epsilon P_2
\end{equation}
as functions. For fixed \(\epsilon\) the first two identities and the
degree-four interpolation argument give the polynomial identity
\[
         J(x,\epsilon,1,h)=(x^3-x)L_\epsilon(x,h),\qquad
         \deg L_\epsilon\le1 .
\]
Indeed the coefficients of \(h_i^3-h_i\) vanish by the corresponding
derivatives. On this slice \(J_x\) thus equals \(-L_\epsilon\) as a
function. By \eqref{three:slices} and quadratic interpolation the
polynomial \(P_2(x,\epsilon,1,h)\) is affine linear. Comparing terms
of degrees two and four in \(x,h\), respectively, yields
\begin{equation}\label{three:top}
          P_2(x,0,0,h)=0,\qquad
          J(x,0,0,h)=x^3 L_\epsilon^{(1)}(x,h),
\end{equation}
where the superscript denotes the homogeneous linear part.

Take \((x,y,z)=(1,0,0)\). Any zero here would remain a zero for every
\(t\), with all other coordinates fixed. The coefficient of \(t\) in the
derivative with respect to \(z\) is \(2(s+P_1)\), so \(s+P_1=0\) would
be necessary. But the derivative with respect to \(s\) would then equal
\(2\lambda\ne0\). Consequently, for every \(h\), the quadratic
\[
          (s+P_1+\lambda)^2+J-2\lambda P_1-\lambda^2
\]
has no root. The constant outside the square must equal one. By
\eqref{three:top} the restriction of \(J\) here is affine linear in
\(h\), so quadratic interpolation shows that \(P_1\) has no pure
quadratic terms in \(h\). Together with \eqref{three:top} this gives
\(P(0,h)=0\) and \(J(0,h)=0\) as polynomial identities. Thus
\(x=y=z=0\) is a zero subspace of codimension three. This proves
Proposition~\ref{three:main}.

\begin{corollary}\label{three:modnine}
Under the hypotheses of Proposition~\ref{three:main}, if \(\dim V\ge9\)
then any homogeneous quartic lift \(F\) of \(f\) over \(\mathbf Z_3\) has a primitive zero
modulo nine.
\end{corollary}

\begin{proof}
In the first alternative lift the two quadratic forms and the scalar
arbitrarily to write
\(F=\widetilde c(\widetilde Q_1^2+\widetilde Q_2^2)+3U\).
The three forms \(Q_1,Q_2,\overline U\) have total degree at most eight,
so they have a nonzero common zero over \(k\). Any lift gives the claim.
In the second alternative lift a basis matrix \(B\) for the zero
subspace. Then \(F(Bv)/3\) is an integral quartic in at least six variables
and has a nonzero zero modulo three. The counting argument in both cases
is to sum the product of \(1-P^2\) over the forms \(P\). Each monomial
has some variable of degree less than two and therefore sums to zero in
\(k\). The origin is a common zero, so there is another.
\end{proof}
\section{Free variables and a common radical}\label{cr:section}

Work over \(k=\mathbf F_3\), and write \(N(b)=b_1^2+b_2^2\) for a
two-component column \(b\). We first give a counting argument that
allows arbitrary dependence on the free variables in the second digit
of an integral quartic.

\begin{proposition}\label{cr:small}
Let \(F\) be a homogeneous quartic over \(\mathbf Z_3\) in \(n\ge9\)
variables. Suppose that after an invertible linear change over \(k\)
its reduction depends, as a polynomial, on at most six variables.
Then \(F\) has a primitive zero modulo \(9\).
\end{proposition}
\begin{proof}
Lift the linear change to an integral matrix with unit determinant.
Write the variables as \(z\in k^r\), \(y\in k^b\), where \(r\le6\)
and \(r+b=n\), so \(b\ge3\). With \(f(z)\) the reduction, choose a
homogeneous integral lift \(A(z)\) and write
\[
 F(z,y)=A(z)+3G(z,y),\qquad g=\overline G .
\]
Fix one lift of every scalar in \(k\), lifting zero to zero, and write
\(\widehat z,\widehat y\) for the resulting vectors. Define a function
\(c\) by \(c(z)=A(\widehat z)/3\bmod 3\) when \(f(z)=0\), and by
zero otherwise. The number of pairs whose chosen lift is a zero
modulo \(9\), reduced in \(k\), is
\[
 \sum_{z,y}(1-f(z)^2)\bigl(1-(c(z)+g(z,y))^2\bigr).
\]
For each fixed \(z\), the sum over \(y\) of the term containing
\(c(z)^2\) is zero. The mixed term also sums to zero, since
\(\deg_y g\le4<2b\). Here and below a monomial can have nonzero sum
over a ternary vector space only if each variable occurs to a positive
even power. The displayed count therefore equals
\[
 \sum_{z,y}(1-f(z)^2)(1-g(z,y)^2)=0
\]
in \(k\), by the degree bound \(16<2n\). The zero pair contributes
one, so some nonzero pair has a lift vanishing modulo \(9\). Undoing
the linear change preserves primitivity.
\end{proof}

\subsection{Dimension bounds}

For the remainder of the section, let \(f\) be a homogeneous quartic
on a finite-dimensional \(k\)-space \(V\), with all its rational zeros
singular, and let \(Z\) be their set. For \(z\in Z\), write \(q_z(v)\)
for the coefficient of \(s^2\) in \(f(sz+v)\), and \(R_z\) for the
radical of \(q_z\). The polar form has matrix equal to the Hessian at
\(z\). We say that a rank-two quadratic is anisotropic modulo its
radical if its induced binary form is anisotropic.

A point \(z\ne0\) with \(q_z=0\) gives a free variable. Indeed,
\(f(sz+v)=sC(v)+f(v)\) for \(v\) in a complement of \(kz\).
A nonzero value of \(C\) would give a simple root in \(s\).
Thus the homogeneous cubic \(C\) vanishes identically. To see the
polynomial assertion, reduction by \(X_i^3=X_i\) changes only the
pure cubes of a homogeneous cubic, replacing them by distinct linear
terms. The reduced polynomial is determined by its values by successive
univariate interpolation.

\begin{lemma}\label{cr:dimensions}
Let \(e\in Z\setminus\{0\}\), suppose \(q_e\) has rank two and is
anisotropic modulo its radical, and set \(R=R_e\).
Assume that for every nonzero \(z\in R\cap Z\), the quadratic \(q_z\)
also has rank two, is anisotropic modulo its radical, and has \(R_z=R\).
Then \(W=R\cap Z\) is a linear subspace. Its dimension \(m\) and
codimension \(d\) in \(R\) satisfy
\[
 1\le m\le2,\qquad d\le4,\qquad \dim V=2+m+d.
\]
\end{lemma}
\begin{proof}
Since \(f(se+v)\) has degree at most two in \(s\), translating \(s\)
shows that \(q_e(v+te)=q_e(v)\), so \(e\in R\). For two zeros \(z,y\),
singularity gives
\[
 f(sz+ty)=s^2t^2 q_z(y).
\]
Thus any two points of \(W\) span a space of zeros, which proves
linearity. Fix \(v\notin R\). The quadratic \(z\mapsto q_z(v)\)
on \(W\) has no nonzero zero. Conversely, on any complement of \(W\)
in \(R\) the quartic \(f\) has no nonzero zero. These two facts give
\(m\le2\) and \(d\le4\), respectively. Indeed, a homogeneous polynomial
\(P\) of positive degree \(a\) in more than \(a\) variables has a
nonzero zero over \(k\), as the sum of \(1-P^2\) over the space is zero
in \(k\) and the origin contributes one.
\end{proof}

The binary restriction formula in the proof shows that the hypothesis
on \(z\) can be checked along the lines of zeros through \(e\).
If \(\dim V>6\), the only possibilities for \((m,d)\) are
\((1,4),(2,3),(2,4)\). We treat the two cases with \(m=2\) together.

\subsection{Gluing quadratic norms across the normal directions}

\begin{theorem}\label{cr:theorem}
Under the hypotheses of Lemma~\ref{cr:dimensions}, if \(m=2\) and
\(d\ge3\), then \(f=G_1^2+G_2^2\) as a polynomial, for homogeneous
quadratics \(G_1,G_2\) over \(k\).
\end{theorem}

For an example with \(d=3\) or \(4\), take two columns of variables
\(u,x\) of length two and \(d\) further variables \(w\). Set
\[
 K(x)=\begin{pmatrix}x_1&-x_2\\ x_2&x_1\end{pmatrix},\quad
 B(w)=(w_1^2+w_2^2,w_3^2+w_4^2)^T,\quad
 f=N(K(x)^T u+B(w)),
\]
where \(w_4=0\) if \(d=3\). Every rational zero makes both components
inside \(N\) vanish, so it is singular. At any nonzero point of
\(W=\{x=w=0\}\) the tangent quadratic is \(N(u)N(x)\), with common
radical \(R=\{x=0\}\). The zeros in \(R\) are exactly \(W\).

\begin{proof}
Choose coordinates \(u,x,w\) along \(W\), a complement of \(R\) in
\(V\), and a complement of \(W\) in \(R\), respectively. Both \(u\)
and \(x\) have two components. All partial derivatives restrict to
zero homogeneous cubics on \(W\), hence are identically zero there.
Thus the degree in \(u\) is at most two. For each \(u\in W\), its
tangent quadratic depends only on \(x\), since the \(w\)-directions
are in the common radical. Interpolation of the quadratic coefficients
in \(u\) gives the polynomial expression
\[
 f=u^T M_x u+2u^T A(x,w)+U(x,w).
\]
Here \(M_x\) is a symmetric matrix of homogeneous quadratics in \(x\),
\(A\) is a column of cubics, and \(U\) is a quartic. At \(x=0\), a
nonzero linear part in \(u\) would give a simple root. Hence
\(A(0,w)=0\) as a polynomial by cubic interpolation. Write
\[
 A=L_x(w)+A_1(x,w)+A_0(x)
\]
in descending degrees two, one and zero in \(w\). In particular,
\(L_x\) is linear in \(x\).

For \(x\ne0\), the form \(u^T M_x u\) is anisotropic by the condition
on the tangent quadratic at every nonzero \(u\in W\). Fix one such
\(x_*\ne0\) and change basis in \(u\) so \(M_{x_*}=I\).
Indeed a diagonal anisotropic binary form over \(k\) has coefficients
of the same sign, and \(N(a+b,a-b)=-N(a,b)\). Each \(M_x\) with
\(x\ne0\) therefore represents both nonzero values.

\smallskip
\noindent\emph{The identity on each slice.}
Fix a nonzero \(x\) and complete the square to obtain
\[
 f=(u+M_x^{-1}A)^T M_x(u+M_x^{-1}A)+D_x(w),\qquad
 D_x(w)=U(x,w)-A(x,w)^T M_x^{-1}A(x,w).
\]
A nonzero value of \(D_x\) would produce a simple zero in \(u\).
Hence \(D_x\) vanishes everywhere, and taking \(u=-M_x^{-1}A\) shows
by singularity that all its derivatives in \(w\) vanish everywhere.

A polynomial of degree at most four on \(k^d\) with its values and
all first derivatives zero is identically zero. Indeed, reduction by
\(w_i^3=w_i\) writes it as \(\sum_i(w_i^3-w_i)L_i(w)\), since the
remainder vanishes by interpolation. Each \(L_i\) has degree at most
one. Taking the \(i\)-th partial derivative on the grid gives
\(-L_i=0\), so each \(L_i\) is the zero polynomial. We conclude that
for every \(x\ne0\) we have a polynomial identity in \(w\)
\begin{equation}\label{cr:slice}
 U(x,w)=A(x,w)^T M_x^{-1} A(x,w).
\end{equation}

\smallskip
\noindent\emph{The leading terms.}
Put \(h(w)=U(0,w)\). This quartic is anisotropic since \(R\cap Z=W\).
The degree-four part in \(w\) of \eqref{cr:slice} gives
\[
 h=L_x^T M_x^{-1} L_x=N(B),\qquad B=L_{x_*}.
\]
The quadratics \(B_1,B_2\) are linearly independent, since otherwise
they would have a nonzero common zero in \(d\ge3\) variables by the
degree argument in Lemma~\ref{cr:dimensions}. Over
\(k(i)=\mathbf F_9\), where \(i^2=-1\), we have
\[
 h=(B_1+iB_2)(B_1-iB_2).
\]
The two factors are nonassociate irreducible quadratics. Indeed, a
linear factor over \(k(i)\) would impose at most two homogeneous
linear conditions on \(k^d\). They would have a nonzero solution,
contradicting anisotropy of \(h\). Nonassociation follows from the
linear independence of \(B_1,B_2\). In particular
\(\gcd(B_1,B_2)=1\).

For each \(x\ne0\), the matrix \(M_x^{-1}\) is congruent to \(I\).
Thus \(L_x^TM_x^{-1}L_x\) has a factorization into two conjugate
quadratics obtained from an invertible linear recombination of the
entries of \(L_x\). Unique factorization shows that its entries span
the same space of quadratics as \(B_1,B_2\) over \(k(i)\), hence also
over \(k\) by uniqueness of the coefficients and conjugation. We obtain
\[
 L_x=K(x)B
\]
with \(K(x)\) invertible for each \(x\ne0\). Linearity of \(L_x\)
in \(x\) lets us take \(K(x)\) to be a matrix of linear forms by
extending its values on the two coordinate vectors.

The polynomials \(B_1^2,B_1B_2,B_2^2\) are linearly independent,
as is seen by reducing a relation modulo \(B_1\) and modulo \(B_2\)
and using coprimality. It follows that
\[
 K(x)^T M_x^{-1} K(x)=I,\qquad
 M_x=K(x)K(x)^T\qquad (x\ne0).
\]
The second equality holds at zero as well and is a polynomial identity
by quadratic interpolation.

\smallskip
\noindent\emph{The lower terms.}
At each \(x\ne0\) write
\(K(x)^{-1} A(x,w)=B(w)+C_x(w)+E_x\)
where \(C_x\) is a column of linear forms in \(w\) and \(E_x\) is
constant in \(w\). By \eqref{cr:slice},
\[
 U(x,w)=N(B+C_x+E_x).
\]
Comparing homogeneous parts of degree three in \(w\) gives
\[
 [U]_{w,3}(x,w)=2 B(w)\cdot C_x(w).
\]
The left side is linear in \(x\). The map \(C\mapsto B\cdot C\)
on columns of linear forms is injective, since coprimality in a
relation \(B_1C_1=-B_2C_2\) forces a quadratic to divide each linear
form. Extending the values of \(C_x\) on the two coordinate vectors
linearly in \(x\) gives a bilinear column \(C(x,w)\) agreeing with
\(C_x\) for every nonzero \(x\).

Similarly the degree-two part gives
\[
 [U]_{w,2}(x,w)-N(C(x,w))=2B(w)\cdot E_x.
\]
The left side is quadratic in \(x\). The linear map from constant
columns \(E\) to \(2B\cdot E\) is injective by linear independence
of \(B_1,B_2\). It has a linear left inverse on the space of quadratics
in \(w\), obtained by extending a basis of its image. Applying this
inverse to the left side gives a homogeneous quadratic column \(E(x)\)
agreeing with \(E_x\) for each nonzero \(x\).

Put \(P=B+C+E\). Then \(A=K(x)P\) for nonzero \(x\), and both sides
vanish at \(x=0\). Their difference is a homogeneous cubic column,
so this is a polynomial identity. Consequently
\[
 f=N(K(x)^T u+P(x,w))+T(x,w),\qquad T=U-N(P).
\]
For every \(x\), including zero, \(T(x,w)=0\) as a polynomial in \(w\).
The coefficients of positive-degree monomials in \(w\) are homogeneous
in \(x\) of degree at most three and so vanish identically. Thus \(T\)
is a quartic in \(x\) alone. For each nonzero \(x\), choose any \(w\)
and solve \(K(x)^T u+P=0\). This gives a zero of \(f\), so
\(\mathrm dT=0\) at \(x\) by singularity. The derivatives also vanish
at the origin. The degree-four interpolation argument above now yields
\(T=0\), as required.
\end{proof}

\begin{corollary}\label{cr:modnine}
Suppose the reduction of a homogeneous quartic \(F\) over
\(\mathbf Z_3\) in \(n\ge9\) variables is a pullback by a linear map
of a form satisfying Theorem~\ref{cr:theorem}. Then \(F\) has a
primitive zero modulo \(9\).
\end{corollary}
\begin{proof}
The polynomial identity as a sum of two squares persists under pullback.
Lift the resulting quadratics \(G_1,G_2\) and write
\(F=\widetilde G_1^2+\widetilde G_2^2+3H\).
The sum of \((1-G_1^2)(1-G_2^2)(1-\overline H^2)\) over \(k^n\)
is zero in \(k\) by the bound \(16<2n\). As the origin contributes one,
there is a nonzero common zero, and any integral lift is a primitive
zero of \(F\) modulo \(9\).
\end{proof}
\section{A single common-radical direction with four complementary variables}\label{last:section}

We finish the case $m=1$, $d=4$ of the preceding dimension
analysis. Work after removing the translation kernel over
$k=\mathbb F_3$. Write $s$ for the coordinate on the line
$W$, $x$ for two coordinates transverse to $R$, and $w$ for
four complementary coordinates inside $R$. In particular,
$h(w)=f(0,0,w)$ is anisotropic. Write
\[
 f(s,x,w)=q(x)s^2+2sC(x,w)+U(x,w),
 \qquad U(0,w)=h(w).
\]
Here $q$ is anisotropic binary and $C(0,w)=0$ as a polynomial:
a nonzero value would give a simple linear root in $s$, and a
homogeneous cubic is determined by its rational values.
Thus $C(x,w)$ has degree at most two in $w$.

\begin{proposition}\label{last:theorem}
Under the assumptions just stated, if all rational zeros are
singular and their tangent forms have rank at most two with
anisotropic nondegenerate quotient, then $f$ is a norm.
\end{proposition}

\begin{proof}
For each fixed $x\ne0$ put $q=q(x)$ and
\[
 J_x(w)=q U(x,w)-C(x,w)^2.
\]
Then $qf=(qs+C)^2+J_x$. As in the proof of
Proposition~\ref{one:theorem}, $J_x$ takes values in
$\{0,1\}$ and at a zero its linear term is zero and its
quadratic term is a square. Let $C_2$ denote the part of
$C(x,w)$ quadratic in $w$. The term of degree four in
$J_x$ is $q h-C_2^2$. If $J_x$ is constantly $1$ as a
function, Lemma~\ref{af:missing} applies with $B=C_2$,
since $q h$ is anisotropic. This is impossible.
In the exceptional case of Lemma~\ref{af:slice}, the degree
four part restricted to $T=0$ is zero, even after translating
the origin. On that three-dimensional space $C_2$ has a
nontrivial zero. This again contradicts anisotropy of $h$.
Thus $J_x$ is a square polynomial for every $x\ne0$.

Consequently for each such $x$ we can write, as an identity
in $(s,w)$,
\begin{equation}\label{last:fiber}
 f=N\bigl(a_x s+B_x(w)+L_x(w)+b_x\bigr).
\end{equation}
Here $N(v)=v\cdot v$ on $k^2$, $B_x$ is a pair of quadratic
forms, $L_x$ is linear and $a_x,b_x$ are vectors in $k^2$.
A factor $-1$ is absorbed by the binary similitude used in
Section~\ref{one:section}. We have $N(B_x)=h$.

Fix one pair $B=(B_1,B_2)$ arising this way. Over
$k(i)=\mathbb F_9$, $i^2=-1$, the quadratics $B_1\pm iB_2$
are irreducible: a linear factor over this extension would
vanish on a $k$-subspace of dimension at least two, yielding
a nontrivial zero of $h$. They are not proportional, since
a single quadratic form on four variables has a nontrivial
zero. Unique factorization shows that every other pair
$B_x$ differs from $B$ by an orthogonal transformation:
the factors can be exchanged, and the permissible scalar
has norm one. Make this change in \eqref{last:fiber} to
arrange $B_x=B$ for all $x$. In particular $B_1,B_2$ are
independent and coprime.

We record explicitly why the remaining coefficients in
\eqref{last:fiber} can be chosen with the correct degrees
in $x$. The coefficient of $s$ of degree two in $w$ gives
$C_2(x,w)=a_x\cdot B(w)$, so $a_x$ is linear in $x$.
The degree-three term of $U$ in $w$ is $2B\cdot L_x$.
The map $L\mapsto B\cdot L$ on pairs of linear forms is
injective, since $B_1,B_2$ are coprime of degree two. Thus
$L_x$ is linear in $x$. Finally the term of degree two in
$w$ in $U$ is $N(L_x)+2B\cdot b_x$, so $b_x$ is homogeneous
quadratic in $x$. In all three statements a linear left
inverse on coefficient spaces, extended to the surrounding
space, gives the indicated polynomial formulas.

The right side of \eqref{last:fiber} now defines a single
homogeneous quartic, also equal to $f$ for $x=0$. Their
difference vanishes as a function, so it is of type
\eqref{af:alternating}. It vanishes as a polynomial in $(s,w)$
for each fixed $x$, hence the only possible term is
$\lambda(x_1^3x_2-x_1x_2^3)$. For each nonzero $x$ we proved
$J_x$ has a zero, which gives a zero of $f$ with that $x$.
Both the norm and $f$ have zero gradient there, whereas
the indicated term has nonzero gradient if $\lambda\ne0$.
This proves the polynomial identity.
\end{proof}

\section{Completion of the classification and the local question}

\begin{proof}[Proof of Theorem~\ref{classification}]
The cases $p\ge7$ and $p=5$ are covered by
Theorems~\ref{lg:thm} and~\ref{five:thm}. Suppose $p=3$.
Proposition~\ref{four:main} and the result
\ref{sr:main} dispose of ranks at least three and of the
split rank-two case once all ranks are at most two.
A rank-one point is handled by Proposition~\ref{one:theorem}.

Factor out the subspace of translations which leave $f$
unchanged as a polynomial. This is the set of $v$ such that
$f(z+tv)=f(z)$ identically in $z,t$. It is linear by
composition. A zero with $q_v=0$ belongs to this subspace,
since $f(z+tv)$ is then at most linear in $t$, and any
nonzero value of the linear coefficient gives a simple
root. This coefficient is a homogeneous cubic and thus
vanishes identically. Conversely every translation direction
is such a zero. On a complement there is therefore no
nonzero zero of tangent rank zero. If the complement has
dimension at most six the third alternative applies. In
higher dimension Chevalley--Warning gives a nonzero zero,
and all the remaining tangent forms at such zeros have
rank two and anisotropic quotient.

For two independent points $e,h$ on a line of zeros the
codimension of $R_e\cap R_h$ is two, three or four.
If four or three ever occurs, apply respectively the
results \ref{tr:theorem} and \ref{three:main}. In the
remaining case all such pairs have equal radicals.
By \ref{cr:dimensions}, for any nonzero zero $e$ the set
$W$ of zeros in $R_e$ is a linear subspace of dimension
$m\le2$ and $d=\dim(R_e/W)\le4$. Thus the dimension after
removing translations is $2+m+d$. If it is at least seven,
then $m=2$, $d\ge3$, or $m=1$, $d=4$. The former is
handled by \ref{cr:theorem}, the latter by
Proposition~\ref{last:theorem}. The conclusions lift through
the quotient, proving the classification.
\end{proof}

\begin{corollary}\label{minimal}
If a quartic in $n\ge17$ variables is anisotropic over
$\mathbb Q_p$ for $p$ odd, it has a primitive integral model,
after a linear change and scalar multiplication, whose
reduction either is a scalar multiple of a binary anisotropic
norm of two quadratic forms or, when $p=3$, depends on at
most six linear forms.
\end{corollary}

\begin{proof}
For $T\in\mathrm{GL}_n(\mathbb Q_p)$ write $a(T)$ for the
minimum valuation of the coefficients of $F(TX)$. Maximize
\[
 n a(T)-4v_p(\det T).
\]
This integer is bounded above. Indeed $v_p(F(x))$ on
primitive integral vectors has an upper bound $M$ by
compactness and anisotropy. If $b$ is the smallest valuation
of any entry of $T$, a column attaining $b$ gives
$a(T)\le 4b+M$, while $v_p(\det T)\ge nb$. Scale the
maximizing model to have minimum coefficient valuation zero.
A nonsingular residue zero would lift to a nontrivial
$p$-adic zero by the simple-root form of Hensel's lemma.
If the reduction vanishes identically on a subspace of
codimension $r\le4$, lift an adapted basis and multiply the
$r$ transverse variables by $p$. This increases the objective
by at least $n-4r>0$, a contradiction.
\end{proof}

For a fixed integral model, primitive zeros at every precision
would yield a $p$-adic zero. Indeed the corresponding subsets
of the compact set of primitive vectors are closed, nested
and nonempty. The assertion about $p^2$ alone cannot be
used in that argument. Even a primitive model of an
anisotropic form can have a primitive zero modulo $p^2$:
$X^4+p^2Y^4$ is an example by comparison of valuations.
Consequently neither the congruence theorem nor
Corollary~\ref{minimal} answers the seventeen-variable
question.

\subsection*{Formal verification and use of AI}
A separate Lean 4 project verifies a reduction of the original
$p$-adic problem.
The existence of an odd-prime $p$-adic counterexample in at
least seventeen variables is equivalent to the existence of
a seventeen-variable quartic over some
$\mathbb Z/p^a\mathbb Z$, $a\geq1$, with no zero on any chart
where a coordinate is fixed to one. In particular the exponent
is existential and is not fixed at two. Allowing exponent
zero makes no difference, since the zero ring has no such
obstruction. The formalization does not cover the finite-field
classification or Theorem~\ref{main}. The proofs in this paper
are independent of the Lean project. The finite checks use
the explicitly specified enumerations over prime fields.

OpenAI Codex agents contributed to the mathematical arguments,
the computer checks, the Lean formalization, the writing, and
the review of this manuscript. These checks do not constitute
independent external peer review.

\end{document}